\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.48in,textheight=9.04in,top=.94in,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{24,72,105}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={Exact Parallel Submodular Function Minimization},
  pdfauthor={Qian Peng and Peiwei Wu},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}

\newtheorem{alemma}{Lemma}
\newtheorem{aprop}[alemma]{Proposition}
\newtheorem{acor}[alemma]{Corollary}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\OO}{\widetilde O}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\poly}{poly}
\newcommand{\arx}[1]{\href{https://arxiv.org/pdf/#1}{arXiv:#1}}
\newcommand{\intro}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\topic}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\title{\bfseries\LARGE Exact Parallel Submodular Function Minimization}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 21, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
For submodular functions on $n$ elements with polynomially bounded integer values,
we recover all minimizers with probability at least $0.99$ in
$O(\sqrt n\log^{13/4}n)$ adaptive rounds of exact subset evaluations.
For an arbitrary binary bound $M\ge1$ on absolute values, the round
bound increases by a factor of $O(\min\{n^2,1+\log_n(2M)\})$ for $n\ge2$.
The total number of queries is polynomial in $n$ alone, and sequential
bit time is polynomial in $n$ and $\log(2M)$ on every run.
Simultaneous membership constraints let us reduce the range while
keeping the precision of each continuous problem independent of $M$.

At width $n^a$ for fixed $a\ge1$, distinguishing minimum zero from
minimum one with success at least $2/3$ on each input can require
$\Omega_a(n/\log n)$ rounds already at $\log_2 M=\Theta_a(n/\log n)$.
We interpolate down to $\Omega_a((n/\log n)^{1/3})$ at $M=n$.
At this range the lower and upper exponents are $1/3$ and $1/2$.

For real-valued submodular functions determined by counts in $p$
unknown parts, we find a minimizer in $O(p^7)$ rounds. The query
bound is $O(p^9+n^2p^2)$ deterministically and
$O(p^9+np^2\log(p+1))$ with success probability at least $0.99$.
Neither algorithm is given $p$. A failed optimality test on a guessed
partition identifies a representative of a new part.
\end{abstract}

\section{Introduction}\label{sec:intro}
When does the magnitude of an integer matter to an algorithm that
receives it in a single oracle reply? In parallel submodular minimization,
the magnitude can determine how many times the algorithm must wait for
answers. On $n$ elements, polynomially bounded values allow a square-root
number of rounds up to logarithms. With $O(n/\log n)$ bits per value,
a function can conceal a sequence of decisions that requires
$\Omega(n/\log n)$ rounds at any fixed polynomial width.

There is a second parameter behind this contrast. Several lower bounds
hide an ordered partition and return a function of the counts in its
parts. If the partition were known, contracting it would suffice to find
a minimizer. We show that the number of parts alone controls the number
of rounds even when the partition is hidden. The algorithm tests whether
a solution found after contraction is valid on the original ground set.
It can stop before it learns all the parts. Even a single exceptional
element can evade random prefix queries. Checking singletons and their
complements lets us handle parts of every size at a cost linear in $n$
for fixed $p$.

\subsection{Model and results}
Throughout, $\log$ denotes the natural logarithm unless a base is indicated.
Let $V=[n]$ and let $f$ be a set function satisfying
\[
 f(X)+f(Y)\ge f(X\cap Y)+f(X\cup Y)\qquad (X,Y\subseteq V).
\]
For the range bounds $f$ is integer valued and we are given an integer
$M\ge1$ in binary with $|f(X)|\le M$ for all $X$.
The offset $f(\varnothing)$ is arbitrary. The only access to $f$ is by
submitting a subset and receiving its exact value. In a round the whole list
of subsets is fixed before any reply to that list. The width is the largest
list size. The input is fixed independently of the algorithm's private coins.
A round bound is a worst-case cap. In lower bounds the coin space can
be any probability space with measurable success events.

Integer replies use ordinary signed binary notation of length $O(1+\log(2M))$.
We charge for random bits, writing the queries, reading the replies and all
local computation. The oracle's private cost of generating a reply is excluded.
We count adaptive rounds separately from sequential bit time. We make no
claim about the parallel depth of the intervening arithmetic. One batch
reads the whole table for $n\le1$, and a known zero bound gives the answer
immediately. Henceforth $n\ge2$. Put
\[
 D=n+2,\qquad L=\log D,\qquad
 s=\min\{D^2,\,3+\ceil{\log_D(2M)}\}.
\]

\begin{theorem}[Uniform bit complexity]\label{thm:upper}
One uniform randomized algorithm returns a minimizing set, its value and
a description of all minimizers by fixed bits and implications
$i\in X\Rightarrow j\in X$, with probability at least $0.99$.
Its worst-case costs, including unsuccessful runs, are
\[
 \boxed{\begin{aligned}
 O(\sqrt n\,L^{13/4}s)&\quad\text{adaptive rounds},\\
 D^{O(1)}&\quad\text{total subset queries},\\
 \poly(n,\log(2M))&\quad\text{sequential bit operations}.
 \end{aligned}}
\]
All polynomial exponents are absolute.
\end{theorem}

In particular both the width and the total query bound are independent of $M$.
The round estimate can be written
\[
 O\!\left(\sqrt n\,L^{9/4}\min\{\log(2nM),\,D^2 L\}\right).
\]
Thus it is linear in the bit length of the range up to a strongly polynomial
cap on rounds. Reading large replies still costs their bit length.
The weaker $O(\sqrt n\,\log^{13/4}(2nM))$ follows immediately. The
bound is $o(n)$ when $\log(2M)=o(\sqrt n/L^{9/4})$, in particular for
every fixed polynomial range. The polynomial degrees in our construction
are very large.

\begin{theorem}[Range and adaptivity]\label{thm:lower}
Fix $a\ge1$. Suppose the width is at most $n^a$, and put
$L_2=\ceil{\log_2(n+2)}$. For $M\ge n$ let
\[
 b=\min\{\log_2 M,\,n/L_2\},\qquad
 \ell=\left\lceil\log_2\left(2+\frac{n}{bL_2}\right)\right\rceil.
\]
For sufficiently large $n$, even distinguishing minimum zero from minimum
one on nonnegative integer inputs bounded by $M$, with probability at least
$2/3$ on each input, requires
\[
 \boxed{\ \Omega_a\!\left((n/L_2)^{1/3}(b/\ell)^{2/3}\right)
                  \quad\text{adaptive rounds}.\ }
\]
For $C'_a L_2\le M\le n$ the bound is $\Omega_a((M/L_2)^{1/3})$ for a
constant $C'_a$. For each such $n,M,a$ there is a public
integer $d\in[0,M]$ for which
the same bounds hold on signed inputs with $f(\varnothing)=0$,
$|f|\le M$ and decision values $-d,1-d$. In either model the corresponding
lower bound applies to $R+1$ if an $R$-round algorithm finds a minimizing
set with probability at least $2/3$ on every input in the range.
\end{theorem}

The lower bound allows arbitrary local computation. For bit lengths
polynomial in $n$, any fixed polynomial width in $n$ and $\log(2M)$
is covered by increasing $a$. Three examples follow.
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}ll@{}}
\toprule
Value bound & Required rounds\\
\midrule
$M=n^{c}$, fixed $c\ge1$ & $\Omega_{a,c}((n/\log n)^{1/3})$\\
$\log_2 M\asymp\sqrt n$ & $\Omega_a(n^{2/3}/\log n)$\\
$\log_2 M\asymp n/\log n$ & $\Omega_a(n/\log n)$\\
\bottomrule
\end{tabular}
\end{center}
Thus no fixed power saving over linear depth can hold across all
ranges. At $M=n$, the lower and upper exponents here are $1/3$ and $1/2$.

\intro{Unknown parts}
Call $f$ \emph{partition submodular} with $p$ parts if it is submodular
and some partition of $V$ into $p$ nonempty parts makes $f(S)$ a function
only of the $p$ intersection sizes. The only oracle is still $S\mapsto f(S)$.
Chakrabarty, Chen and Khanna \cite[\S6]{CCK} ask whether the round count
can be polynomial in $p$ independently of $n$.

\begin{theorem}[Hidden partitions]\label{thm:partition}
For real-valued partition submodular functions with $p$ parts, the
minimum and a minimizing set can be found in $O(p^7)$ rounds.
The total query bounds are
\[
 \begin{array}{ll}
 O(p^9+n^2p^2)&\text{deterministically},\\
 O(p^9+np^2\log(p+1))&\text{with success probability at least $0.99$.}
 \end{array}
\]
Neither the partition nor $p$ is given. The bounds hold on every run.
Local work is polynomial in $n$ in exact arithmetic with comparisons.
For rational values it takes polynomial bit time in $n$ and the maximum
reply length. The deterministic algorithm can represent all minimizers
in the same round bound with at most $(n+2)^2$ times as many queries.
\end{theorem}

This answers the round question deterministically. CCK also ask about
$O(n+\poly(p))$ and $O(n\cdot\poly(p))$ queries \cite[\S6]{CCK}.
The randomized bound achieves the second target. The first would
require removing the dependence on $p$ from the coefficient of $n$.
CCK describe an $O(n)$-query algorithm for their own lower-bound
instances. On the family used for Theorem~\ref{thm:lower}, the round
complexity is linear in the number of parts. Theorem~\ref{thm:limits}
examines how far the same conclusion extends to other prices and block
sizes.

\subsection{Comparison with earlier bounds}
In their NeurIPS 2023 paper, Chakrabarty, Graur, Jiang and Sidford (CGJS)
\cite[Theorems 1.3 and 1.4]{CGJS23} give two algorithms for integer inputs
with $f(\varnothing)=0$ and $|f(S)|\le M$. One uses
$\OO(n^{1/3}M^{2/3})$ rounds and $\OO(n^2M^2)$ queries. The other uses
two rounds and $O(n^{M+1})$ queries. Tildes suppress logarithmic factors.
For our inputs, one query gives $f(\varnothing)$. Subtracting this value
preserves the minimizers and gives the normalized bound $2M$.
Theorem~\ref{thm:upper} answers their first question in
\cite[\S4]{CGJS23} by giving sublinear dependence on $n$ and
polylogarithmic dependence on $M$. For sparse minimizers the
parallel result of Graur, Jiang and Sidford \cite[Theorem 1.1]{GJS} has
a seventh power of the sparsity bound. We impose no sparsity condition.

\par\medskip\noindent\textbf{Which comparison is relevant?}\enspace
For a fixed polynomial range, the dependence on $M$ in the first CGJS
bound can dominate its smaller power of $n$. Our bound has a smaller
power of $n$ for $M=n^c$ with fixed $c>1/4$, whereas for $0<c<1/4$
the CGJS bound for one minimizer has a smaller power. For constant $M$
their two-round algorithm is preferable. More generally, a bound for
one minimizer can be used on all feasible pins in parallel to recover
the entire minimizing family, at a polynomial increase in width and
with amplification when necessary.

The total number of queries is a different objective. For example,
Ene and Nguyen \cite[Theorem~1 and \S8]{EN} give a strongly polynomial
algorithm using $O(n^2\log n)$ evaluations. Their accounting includes
a sequence of implication discoveries as well as the batches of prefix
queries. A bound on the number of cutting planes alone does not count
all the adaptive rounds. At the other extreme, a small number of
separation calls can coexist with exponential local work, as in
Jiang \cite[Corollary~1.3(b)]{Jiang}. A greedy subgradient can be nonzero even at a
minimizer \cite[Remark~6.13]{JLSZ}.

\intro{What follows from arithmetic bounds}
The square-root round exponent itself has a short explanation in the
arithmetic model. The global objective $p$ of Section~\ref{sec:prefix}
is $1$-Lipschitz and has a minimizing vertex $x_*$. The rescaling
$z\mapsto p(nz)/n$ preserves the Lipschitz bound, and $\|x_*/n\|\le1$.
On the Euclidean unit ball at accuracy $D^{-10}/n$,
the value-oracle estimate of Peng and Wu \cite[Theorem 1]{PW}
then gives $O(\sqrt n\,L^{13/4})$ rounds at polynomial width since
$\log(2n^2D^{10})=O(L)$. Each run fails with probability at most $0.01$.
Running $\ceil{12\log_{100} D}$ independent copies in parallel and taking
the best actual pinned value after decoding gives failure at most $D^{-12}$.
A bound on real arithmetic
with unit-cost oracle comparisons leaves open the size of words needed to
form the next batch.

Our proof works directly with global values of $p$. \hyperref[app:start]{Appendix A}
develops the shrinking Gaussian frame construction of \cite{PW} for this
interface and supplies a finite bit schedule, including all unsuccessful
branches. All required estimates are proved here. In particular we never
ask a real oracle to compute a difference or to make a comparison. The
two other questions in \cite[\S4]{CGJS23}, on high-accuracy optimization
of general convex functions on a cube and on $\poly(M)$ rounds with
$\poly(n)$ queries, are outside our conclusions.

\par\medskip\noindent\textbf{How many bits force nearly linear depth?}\enspace
At STOC~2020, Balkanski and Singer \cite{BS20} proved that submodular
minimization requires $\Omega(\log n/\log\log n)$ rounds with polynomially
many queries.
Chakrabarty, Chen and Khanna \cite[\S1, Theorem 1]{CCK}
obtained $\Omega_a((n/\log n)^{1/3})$ rounds even for the minimum value
at signed range $[-n,n]$. CGJS \cite[Theorem 1.2]{CGJS22} obtained
$\Omega_a(n/\log n)$ rounds for finding a minimizer at unrestricted range.
Their recursion already
allows integer values with $O_a(n)$ bits. Indeed, at a level with $m'$
remaining elements the new denominator divides $8m'$ apart from the
recursive call \cite[\S3.2, Eq.~(6)]{CGJS22}. Clearing these factors over
$O_a(n/\log n)$ levels costs at most $(8n)^{O_a(n/\log n)}=2^{O_a(n)}$.

The cost of moving from one block to the next matters. Charging
$\Theta(\log n)$ bits per block would permit on the order of
$\min\{\log_2 M,n\}/\log n$ blocks. The resulting round bound for
$M\ge16(n+1)^2$ would be of order
$n^{1/3}\min\{\log_2 M,n\}^{2/3}/\log n$.
Indeed \eqref{eq:pack} below allows this many blocks with a sufficiently
small constant, rounding up to one if necessary.
At $\log_2 M\asymp n/\log n$ this expression has order $n/\log^{5/3}n$.
Theorem~\ref{thm:lower} gains a factor of order $\log^{2/3}n$ there.
The change is to charge each later element according to the block containing
it. A block with $r$ parts then costs only $11+2\log_2 r$ additional bits.
In particular, $r=16$ costs just 19 bits.

\subsection{Structure of the arguments}
Section~\ref{sec:ring} uses the ring-family viewpoint of Lee, Sidford and
Wong \cite[\S15.2.1]{LSW}, Dadush, V\'egh and Zambelli \cite[\S4]{DVZ}
and Graur, Jiang and Sidford \cite[Definition 7.1]{GJS}.
Schrijver \cite[\S6]{Schrijver} gives the closure construction with
element-specific corrections. Here one bound on the parent ring
suffices for every pin. The answers to
different pairs of membership constraints need not agree on a single
minimizer. Their unions and intersections suffice. We measure the range
once on the parent family, round every constrained function on that scale
and recover ordinary subset queries by sorting the coordinates of a point.

\hyperref[app:start]{Appendix A} proves the continuous step. A local search uses one
batch of values. If the search fails, it separates a proposed minimizer from
the true one. Two convex minimizations convert this separation into a vector
whose outer product can be charged to a single matrix. A Gaussian experiment
uses the vector to control the number of failures. Its crucial observation is
a product of two probes with a common outer draw. It estimates a conditional
square whose drift can be evaluated before the next prediction.

Section~\ref{sec:blocks} proves the lower bound independently. A balanced
query has exactly the same reply for both terminal bits even though the
optima differ. In Section~\ref{sec:partition}, cyclic rotations lift an
optimality certificate from a quotient. A failed equality gives a pair
of elements of different types. We turn these pairs into representatives
and use a random order with one element moved to the front to reduce
the query cost. Section~\ref{sec:limits} bounds the depth achievable
by the two suffix chains even if an arbitrary rule simulates replies from
a bounded prefix. Lean~4 proves both rates of Theorem~\ref{thm:lower}
and selected lemmas for Theorem~\ref{thm:upper}.
Section~\ref{sec:checks} specifies the scope of these proofs and the
finite checks.

\section{Changing scale without losing minimizers}\label{sec:ring}
Call a nonempty family of subsets a \emph{ring} if it is closed under
binary intersection and union. The minimizers of $f$ form a ring, since
the sum of the costs of the intersection and union of two minimizers cannot
exceed twice the minimum $f_*$. A useful feature of rings is that pairwise
membership information determines the whole family.

\subsection{Witnesses and a common scale}
Adjoin two labels $\top,\bot$ that are always present and always absent,
respectively. Suppress them in evaluations. A \emph{pattern} $(i,j)$ means
that $i$ is present and $j$ absent. A missing pattern gives an implication
$i\Rightarrow j$ and patterns involving the two labels include the unary
constraints. The pattern $(\top,\bot)$ is unrestricted.

For a nonempty collection $\mathcal W$ keep exactly those assignments
all of whose patterns occur in $\mathcal W$. This gives the smallest ring
containing $\mathcal W$. Indeed every implication is preserved under
intersection and union. Conversely, given a surviving $X$, choose
$W_{ij}\in\mathcal W$ realizing each of its patterns. In augmented notation
\[
 X=\bigcup_{i\in X}\ \bigcap_{j\notin X} W_{ij}.
\]
Each intersection contains its own $i$ and excludes every label outside
$X$. Both index sets are nonempty. The excess $f-f_*$ is nonnegative and
submodular. Thus either a union or an intersection has excess at most the
sum of the two input excesses. If the witnesses have excess at most $t$,
the displayed expression costs at most $D^2t$, counting repeated leaves.

For example, take the values on $\varnothing,\{1\},\{2\},\{1,2\}$ to be
$0,1,0,0$, respectively. The two extreme sets realize every unary choice.
Keeping just this information would admit the nonminimizer $\{1\}$.
The missing pattern $(1,2)$ excludes it.

\intro{Computing on a ring}
Represent the implications by a directed graph, contract classes of
mutually implying elements and propagate presences to prerequisites and
absences to dependents. A class forced both ways certifies infeasibility.
Otherwise the forced presences alone give a feasible bottom. The free classes
form a partially ordered set with prerequisites first. Its ideals, expanded
to the original elements and joined to the bottom, are exactly the sets in
the ring. Pinning a pattern amounts to fixing the two labels and repeating
this computation. All these operations use reachability on at most $D$
vertices. Expansion preserves both lattice operations, so $f$ induces a
submodular function $F$ on ideals.

For each free class $i$ let $L_i$ be its strict predecessors and $U_i$ the
complement of its weak up-set. Both permit adding $i$, and every legal
base $T$ satisfies $L_i\subseteq T\subseteq U_i$. Write
$\partial_i F(T)=F(T+i)-F(T)$. Applying submodularity to the smaller base
with $i$ added and the larger base without it gives
\[
 \partial_i F(L_i)\ge\partial_i F(T)\ge\partial_i F(U_i).
\]
Write $A_f$ for the largest absolute endpoint marginal, zero if there are
none. The oscillation $w$ on this ring satisfies
\[
 A_f\le w\le nA_f=:R_f .
\]
Indeed we can go from one ideal to another by deleting down to the
intersection in reverse topological order and then adding in topological
order. Each differing class is used once. The at most $4n$ endpoint
queries and the at most $D^2$ bottom queries for all feasible pins fit
in a single batch. The graph determines the pins before the batch.

\begin{lemma}[One restriction]\label{lem:phase}
Suppose the parent ring contains every minimizer. When $R_f=0$ the parent
is exactly the minimizing family. Otherwise let $e_f=R_f/(16D^4)$.
For each feasible pattern find a member of its pinned ring within $e_f$
of the pinned minimum. If $v$ is the smallest true value of these answers,
retain all answers of value at most $v+e_f$. Their generated ring contains
every minimizer and has scale at most $R_f/(8D)$.
\end{lemma}
\begin{proof}
The oscillation bound gives the zero test. The unrestricted pattern gives
$f_*\le v\le f_*+e_f$. Every pattern realized by a minimizer has pinned
minimum $f_*$ and therefore has a retained witness. This remains true if
the calls under different pins return different near-minimizers. The
generated ring contains all minimizers and lies in the parent. Every
retained excess is at most $2e_f$. By reconstruction the new oscillation
$w'$ and the new endpoint scale satisfy
\[
 w'\le2D^2e_f,\qquad R_f'\le n w'\le R_f/(8D). \qedhere
\]
\end{proof}

\subsection{Submodular rounding on the pinned quotient}\label{sec:rounding}
Use the scale $R_f>0$ measured on the \emph{parent} even if the pinned
function is constant. A pinned problem with no free classes is answered by
its bottom. Otherwise let $F$ now denote the induced pinned function, so
$F(\varnothing)$ includes the cost of that bottom. For a set $S$ of free
classes write $\cl(S)$ for its prerequisite closure and put
\[
 g_{\rm p}(S)=\frac{F(\cl(S))-F(\varnothing)}{R_f}
               +|\cl(S)\setminus S|.
\]
On ideals, $F/R_f+|\cdot|$ is submodular and nondecreasing. A strict
inclusion adds at least one class while the normalized cost can drop by at
most one. Closure preserves unions and sends an intersection into the
intersection of the closures. Applying submodularity and then monotonicity
shows that composition with closure preserves submodularity. Subtracting
the modular cardinality of the free coordinates and the bottom constant
gives $g_{\rm p}$. Closing a set removes the penalty. Thus
$g_{\rm p}(\varnothing)=0$, $-1\le g_{\rm p}\le n+1$ and its minimum is
the shifted, normalized pinned minimum.

Pad to $n$ coordinates, ignoring the additional elements in $g_{\rm p}$.
Use the \emph{entire} padded set for the cardinality term in
\[
 Q_{\rm set}=D^{12},\qquad
 \bar f(S)=\frac{\floor{Q_{\rm set} g_{\rm p}(S)}+|S|(n-|S|)}{Q_{\rm set}} .
\]
A floor alone can destroy submodularity. For modular weights $(1,1,5)$,
the parent scale is $15$ and $Q_{\rm set}=5^{12}$. The first two singleton
floors sum to one less than the floor at their union. For incomparable
$S,T$ the cardinality term supplies slack $2|S\setminus T|\,|T\setminus S|\ge2$
in numerator units, enough to absorb both downward errors. Comparable
pairs give equality. Hence $\bar f$ is submodular and
\[
 \bar f(\varnothing)=0,\qquad |\bar f|\le D,\qquad
 \|\bar f-g_{\rm p}\|_\infty\le D^2/Q_{\rm set}=D^{-10}.
\]
Here we used $|S|(n-|S|)\le n^2/4$.

To compute the floor, form the signed integer
$u=F(\cl(S))-F(\varnothing)+R_f|\cl(S)\setminus S|$ on the genuine
coordinates. Divide $Q_{\rm set}u$ by $R_f$ with remainder in $[0,R_f)$,
including for negative $u$. Since $R_f\le2nM$, this takes bit time
polynomial in $\log(2M)+\log D$. The retained numerator of $\bar f$ has
magnitude at most $D Q_{\rm set}$. Thus the continuous optimization sees
only $O(\log D)$ bits per set value.

\subsection{A global value oracle and decoding}\label{sec:prefix}
Sort $x\in\R^n$ in decreasing order, breaking ties by index, and form the
prefixes $S_0=\varnothing,\ldots,S_n=V$. Give the element at position $j$
weight $u_{(j)}=\bar f(S_j)-\bar f(S_{j-1})$. For any $T$, we have
$u(T)\le\bar f(T)$ by adding just its elements in this order and using
decreasing marginals. Equality holds on the prefixes. For the vector $u'$
from any other ordering, summation by parts gives
\[
 (u')^\top x=x_{(n)}\bar f(V)+
 \sum_{j<n}(x_{(j)}-x_{(j+1)})u'(S_j)\le u^\top x .
\]
Even when $x_{(n)}<0$, its multiplier is the same for all orders. Hence the
Lov\'asz extension $H_{\rm L}(x)=u^\top x$ \cite{Lovasz} is the maximum
of these linear forms, and every tie order supplies a global subgradient.
Define
\[
 p(x)=\frac{H_{\rm L}(x)+4D\sum_i\dist(x_i,[0,1])}{10D^2}.
\]
One subgradient is $(u+4D\xi)/(10D^2)$ with $\xi_i=-1$ below zero, $+1$
above one and zero on the closed interval. At zero any $\xi_i\in[-1,0]$
works and at one any $\xi_i\in[0,1]$ works. Since $|u_i|\le2D$, the
Euclidean Lipschitz constant is at most $6D\sqrt n/(10D^2)\le1$.
Also $p(0)=0$. A single batch of the $n+1$ closed, expanded prefixes
supplies both value and subgradient. Dummy coordinates affect only the
known cardinality correction.

Clipping to the cube can increase $H_{\rm L}$ by at most $2D$ times the
$\ell_1$ clipping distance and removes $4D$ times that distance in penalty
units. On the cube $H_{\rm L}$ averages the prefix values with probabilities
$1-x_{(1)},x_{(1)}-x_{(2)},\ldots,x_{(n)}$. Thus
$\min p=\min\bar f/(10D^2)\ge-1$ and a minimizing vertex has norm at most
$\sqrt n$. An unscaled Euclidean unit ball could miss every minimizing
vertex, as for a negative cardinality function.

\begin{lemma}[Continuous step]\label{lem:continuous}
For this global $p$ in dimension $d=n$ a uniform value algorithm uses
$O(\sqrt d\,\log^{13/4}(d+2))$ subset rounds, $(d+2)^{O(1)}$ total subset
queries and bit time polynomial in $d,\log(2M)$ on every execution.
For any fixed entering pinned problem it produces a rational $x$ with
$p(x)-\min p\le(d+2)^{-10}$ except with probability at most $(d+2)^{-12}$.
\end{lemma}

We prove the lemma in \hyperref[app:start]{Appendix A}. To decode, clip the returned
point, sort again and query the entire chain, including the empty prefix.
Take a minimum $\bar f$ prefix, discard padding, close and expand.
The prefix has loss at most $10D^{-8}$ for $\bar f$. Converting both ends
back to $g_{\rm p}$ and removing its nonnegative penalty gives loss at most
\[
 R_f(10D^{-8}+2D^{-10})\le R_f/(16D^4),
\]
since $16(10D^2+2)\le D^6$ for $D\ge4$. The same batch supplies the true
value of the chosen set. A small change of coordinates can change a
subgradient abruptly. Our sorts compare recorded rationals exactly and
the only perturbation bound needed here concerns the Lipschitz value.

\subsection{Stopping and bit costs}
\begin{proof}[Proof of Theorem~\ref{thm:upper} assuming Lemma~\ref{lem:continuous}]
Start with the entire cube and run all feasible pins simultaneously at
each phase. Cap the run at $s$ restrictions, followed by a final zero
test and an evaluation of the forced bottom as representative. Compute $s$
by comparing successive powers of $D$ to $2M$, stopping at the cap.
All retention tests use $16D^4(f(W)-v)\le R_f$, including equality.

Every successful nonconstant restriction strictly shrinks the ring by
Lemma~\ref{lem:phase}, since the same ring has the same canonical classes
and scale. It must lose a pattern by the reconstruction identity. There are at most $D^2$ patterns, giving the first cap. Independently, after $j$ successful restrictions,
$R_f\le2nM/(8D)^j$, strictly below one for $j=3+\ceil{\log_D(2M)}$.
Integrality then forces constancy. All minimizers have survived, so the
implication graph describes exactly the minimizing family. Return a fixed
default on inconsistency, loss of all witnesses, an overrun or a failed
terminal test.

There are at most $D^4$ continuous calls. Each entering problem is fixed
before its fresh bits are drawn. Summing conditional probabilities of first
failures costs at most $D^4D^{-12}<0.01$, without requiring independence
among simultaneous pins. Prefix conversion uses one batch per value batch.
The other work adds a constant number of rounds per phase. More explicitly,
with $\nu$ from Section~\ref{sec:A1.1}, an upper bound on the total number
of subset queries, including decoding, is
\[
 (s+1)(4n+D^2)+sD^2(\nu^{162000}+n+1)+1=D^{O(1)} .
\]
For $t$ bits per rational coordinate, compare by cross multiplication.
A common denominator for the dot product and penalties uses at most
$nt+O(\log D)$ bits, and sums require only logarithmically many extra bits
in the number of terms. Section~\ref{sec:A5.6} bounds $t$ by a fixed
polynomial in $D$. Only the raw evaluations, differences, scales, integer
normalizations and comparisons require the original range. Together with
the graph operations this gives the stated sequential bit bound.
\end{proof}

\intro{An additive variant}
For exact real replies in $[-1,1]$ and $0<\eps\le1$, stop instead when
$R_f\le\eps$. The initial scale is at most $2n$, so the same query bounds
hold with $s$ replaced by $\min\{D^2,1+\ceil{\log_D(2n/\eps)}\}$.
With the same probability the returned ring contains all minimizers and
only $\eps$-minimizers. Here we allow exact real arithmetic and comparisons. Only queries
are charged.
The finite alphabet is obtained by threshold comparisons even for real
values. For a nonconstant table of oscillation $W$ and smallest positive
excess $\Delta$, the initial scale is at most $nW$. Once the scale is below
$\Delta$, all remaining sets minimize and the zero test succeeds. Exact
recovery on accurate histories thus takes
$O(\min\{D^2,1+\log_D(W/\Delta)\})$ phases without knowing $\Delta$.

\section{Hidden partitions with separate marginal bounds}\label{sec:blocks}
Hiding a bit at the end of a sequence of partitions poses a difficulty
for an exact oracle. Even a tiny coefficient on the last term of a sum
could reveal the bit in the first reply. We need a block whose optimum
reproduces the next problem but whose typical replies are identical for
every allowed continuation.

We use the parity split and suffix scores of Chakrabarty, Chen and Khanna
\cite[\S\S3--4]{CCK} and the conditional recursion of CGJS
\cite[\S3]{CGJS22}. To preserve submodularity the marginals of the
continuation must fit between two modular branches. Charging the full
range of the continuation to each later element is expensive. Instead
we bound each marginal according to its own block and compare the
\emph{total} branch cost with the score margin for balanced queries.

\subsection{The recursion}
Take multiples of four $r\ge16$ and $g\ge4$. Set
\[
 m=32rg,\qquad s_{\rm b}=rm=32r^2g,\qquad K=2048r^2.
\]
Use $h$ disjoint public blocks of $s_{\rm b}$ elements, ignoring spare
elements. Each block has a hidden ordered partition $P_1,\ldots,P_r$ into
parts of size $m$. Index blocks by $j=1,\ldots,h$ from outside to inside.
Set $A_j=K^{h-j}$. Write $X$ for the queried subset of the current block
and $Y$ for the selection in later blocks, with restrictions $Y_k$. Put
\begin{equation}\label{eq:mass}
 W_j(Y)=\sum_{k>j}A_k|Y_k|,\qquad
 T_j=s_{\rm b}\sum_{k>j}A_k\le\frac{s_{\rm b}A_j}{K-1}<\frac{gA_j}{32}.
\end{equation}
The terminal function $F_{h+1}$ on the empty ground set is a bit
$\chi\in\{0,1\}$. In each block use two chains, one for odd starts and
one for even starts. Each chain consists of $0$, then $\star$, then
the regular starts $t\in[r]$ of its parity in decreasing numerical order.
The supports in a chain are nested, with equality allowed. Set
$\tau=m/2-g$, $\sigma_{\rm b}=m/2-g/4$ and $\gamma=rg/4$.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
State $z$ & Support $B_z$ & Price $p_z$\\
\midrule
$0$ & $\varnothing$ & $0$\\
$\star$ & $P_r$ & $\sigma_{\rm b}$\\
Regular $t$ & $P_t\cup\cdots\cup P_r$ & $(r-t+1)\tau+\gamma$\\
\bottomrule
\end{tabular}
\end{center}
For odd-chain state $u$ and even-chain state $v$ define
\begin{equation}\label{eq:rec}
\begin{aligned}
 J_{\rm b}(X,u,v)&=|X|+p_u+p_v-|X\cap B_u|-|X\cap B_v|,\\
 C_j(u,Y)&=
 \begin{cases}
 W_j(Y)& u=0,\\
 F_{j+1}(Y)& u=\star,\\
 T_j-W_j(Y)& u\text{ regular},
 \end{cases}\\
 F_j(X,Y)&=\min_{u,v}\{ A_j(J_{\rm b}(X,u,v)+g/2)+C_j(u,Y)\}.
\end{aligned}
\end{equation}
All prices, scales and values are integers. Only the odd special state
consults the continuation.

\begin{lemma}[Marginals and the minimizing block]\label{lem:block}
For $1\le j\le h$, the function $F_j$ is submodular, lies in $[0,s_{\rm b}A_j]$
and has marginal of absolute value at most $A_k$ for every element in each
block $k\ge j$. For every fixed $Y$,
\[
 F_j(P_r,Y)=F_{j+1}(Y),\qquad
 F_j(X,Y)\ge F_{j+1}(Y)+A_j\quad (X\ne P_r).
\]
\end{lemma}
\begin{proof}
Induct backwards. With the states fixed, an element of $X$ has coefficient
$-1$ on the intersection of the supports, zero on their symmetric difference
and $1$ elsewhere. Thus
\[
 \min_X J_{\rm b}(X,u,v)=p_u+p_v-|B_u\cap B_v|.
\]
With a zero state this is nonnegative. Two regular lengths $l,k$ have
opposite parity, so the minimum is
$|l-k|m/2-(l+k)g+2\gamma\ge m/2-2rg>0$. A mixed special and regular
pair of length $l$ gives $\sigma_{\rm b}+l\tau+\gamma-m\ge\gamma-5g/4>0$.
For the double special pair
\[
 J_{\rm b}(X,\star,\star)+g/2=|X\mathbin{\triangle}P_r|.
\]
All three continuations are nonnegative. If $j<h$, the child costs at
most $s_{\rm b} A_{j+1}=g A_j/64$, and $g(1/2-1/64)\ge1$. At $j=h$,
$A_h=1$ and $g/2-1\ge1$. Thus every other pair costs at least
$F_{j+1}(Y)+A_j$, whereas the double special pair costs exactly
$F_{j+1}(Y)+A_j|X\mathbin{\triangle}P_r|$. This proves the comparisons.

For the range upper bound take odd start $1$ and even state $0$.
The full suffix cancels $|X|$ for every query. Thus
\[
 F_j(X,Y)\le A_j(r\tau+\gamma+g/2)+T_j
 < A_j s_{\rm b}/2 ,
\]
by \eqref{eq:mass} and $r\ge16$.
For fixed states the two-sided marginal bounds follow from the coefficients
on $X$, the modular branches and induction. They pass to the minimum by
testing a minimizing state pair from each end of an edge.

We verify submodularity jointly in the two sets and two chain states before
minimizing, as in the lattice approach of Topkis \cite{Topkis}. Prices and
independent modular terms give equality. In a support term $-bc$, with
$b$ a set bit and $c$ a support bit, nesting gives the slack
\[
 (b\wedge b')(c\wedge c')+(b\vee b')(c\vee c')-bc-b'c'\ge0.
\]
Each slice of $C_j$ is submodular in $Y$. At a fixed base, the marginal
in block $k$ passes in order through $A_k$, a child marginal and $-A_k$,
a nonincreasing sequence. For $u\le u'$ add the elements of $Y\setminus Y'$
in the same order at $(u,Y\cap Y')$ and $(u',Y')$. Every first marginal
dominates the second. Summing gives
\[
 C_j(u,Y)+C_j(u',Y')\ge C_j(u,Y\cap Y')+C_j(u',Y\cup Y').
\]
Apply the joint inequality to minimizing state pairs. Their meet and join
are feasible at intersection and union, so bounding the corresponding
costs below by the two minima proves the induction.
\end{proof}

The qualification that $Y$ is fixed matters. For $h=2$, $r=16$, $g=2^{21}$
and $\chi=0$, take a minimizing second block and omit one element of $P_r$
in the first. The cost is $A_1=2^{19}$. With the correct first block and
an empty second block it is $g/2=2^{20}$. The fixed-$Y$ comparison suffices
for successive minimization, giving $\min F_1=\chi$. At the empty query
the two zeros attain $A_1g/2$. Every other pair has positive total price
and nonnegative continuation. Subtracting this public offset normalizes
the input and keeps the magnitude bound $s_{\rm b}A_1$.

\subsection{Exact replies from a short prefix}
For $1\le i\le r/2$, retain zero and the regular starts $t\le i+1$ in
each chain, deleting both special states. The restricted formula needs only
an exposed prefix, $|X|$ and the public later counts $|Y_k|$. Indeed a
retained suffix count is $|X|-\sum_{q<t}x_q$, where $x_q=|X\cap P_q|$.
The child value disappears.

\begin{lemma}[Exact simulation]\label{lem:simulation}
If $|x_t-z|\le g/16$ for $i\le t\le r$ and some $z\in\R$, restricting
\eqref{eq:rec} as above gives exactly the same integer.
\end{lemma}
\begin{proof}
Before the continuation, each chain maximizes the scores
\[
 \omega_0=0,\qquad \omega_\star=x_r-\sigma_{\rm b},\qquad
 \omega_t=\sum_{q=t}^r(x_q-\tau)-\gamma .
\]
We show that each deleted state is strictly beaten by a retained state of
its own chain after including the continuation.

For $z\le\tau+g/8$, every start from $i$ onward has score at most
$3rg/16-\gamma=-rg/16$. Zero wins even allowing a branch cost $T_j$
by \eqref{eq:mass}. Otherwise every increment from $i$ onward exceeds
$g/16$. The starts $i,i+1$ beat every later start of the respective parity
since all regular states of a given chain have the same continuation.

For $z\le\sigma_{\rm b}-g/8$, the special score is at most $-g/16$.
Zero wins since the special continuation is nonnegative. Otherwise
$x_q-\tau>9g/16$ for $q\ge i$. For $t=i,i+1$ this gives
\[
 \begin{aligned}
 \omega_t-\omega_\star
 &=\sum_{q=t}^{r-1}(x_q-\tau)+\sigma_{\rm b}-\tau-\gamma\\
 &\ge (r/2-1)9g/16+3g/4-rg/4=(r/32+3/16)g>g/16 .
 \end{aligned}
\]
When $j<h$, the retained branch in either comparison costs at most
$T_j<gA_j/32$. At $j=h$ we have $T_h=0$, $A_h=1$ and
$F_{h+1}=\chi\in\{0,1\}$. In particular $A_hg/16\ge1/4>0$ and
$C_h(\star,Y)-C_h(t,Y)=\chi\ge0$ for regular odd $t$. The even chain
has no continuation. Thus the strict comparisons also hold in the terminal
block, including when a special score is zero. Ties among retained
maximizers leave the reply unchanged.
\end{proof}

\intro{Coupling the adaptive transcripts}
Choose the ordered partitions uniformly and independently and $\chi$ as
an independent fair bit. Fix the algorithm's coins and allow at most $hr/4$
rounds. Pad with empty batches and complete the algorithm arbitrarily on
inconsistent histories within the same caps. A simulator alone sees the
exposed parts. It devotes $r/4$ consecutive rounds to each block in increasing
order. Before round $q$ of the current block it has exposed all earlier
blocks and the first $i-1$ parts of this one. In particular
\[
 1\le q\le r/4\quad\Longrightarrow\quad i=2q-1\le r/2-1,
 \qquad t\le i+1\le r/2\quad\text{for every retained regular start}.
\]
First freeze the entire batch from the simulated transcript. Then expose
parts $i,i+1$. Use the restricted formula on the current block regardless
of balance. Substitute this answer for the continuation in the full formula
on the preceding block and proceed backwards to the first. After the last
assigned round expose the rest of the current block to the simulator.
This procedure never uses $\chi$. By induction its history is measurable
in the exposed parts, so the remaining partition is conditionally uniform.
Conditioning on past agreement with the true oracle could spoil this property.

For a frozen query let $z$ be $m$ times the selected fraction of unexposed
elements. Each remaining count samples $m$ items without replacement.
Conditionally, for $u>0$,
\[
 \Pr(|x_t-z|>u)\le2\exp(-u^2/(2m)).
\]
Reveal the sample sequentially and track the conditional expectation of
the final count. With $p'$ items and $s'$ draws remaining, the two possible
next expectations differ by $1-(s'-1)/(p'-1)$ when both outcomes are
possible. Thus each centered increment lies in $[-1,1]$, including for a
deterministic draw. The chord of the exponential bounds its conditional
moment generating function by $\cosh t\le e^{t^2/2}$, the latter by the
power series. Iterate and apply exponential Markov with $t=\pm u/m$.

Choose $C_a=10^5(\ceil a+10)$ and $g=4C_a rL_2$. At $u=g/16$ the
exponent magnitude is
\[
 g^2/(512m)=g/(16384r)>(a+6)L_2 .
\]
With at most $n$ rounds, $n^a$ queries per round and $n$ counts per query,
the union bound along the simulated path costs at most
$2n^{a+2}e^{-(a+6)L_2}<1/12$ for large $n$. On simultaneous balance the
batch lists and replies agree inductively by Lemma~\ref{lem:simulation}.
Substituting equal continuations preserves every earlier minimum, even at
ties. For fixed coins the simulated decision is
independent of $\chi$. Hence the fraction of correct true decisions
on this finite distribution is at most $1/2+1/12=7/12$. Integrating
the finite sum of true success indicators over the coins contradicts
a guarantee of $2/3$ for every input. In the normalized problem the simulator subtracts the same public
$A_1g/2$ from each answer. For search, evaluate the returned set in a
last batch and test whether its value is the larger of the two promised
values. The width becomes at most $\max(1,W)$ for original width $W$.
For each fixed coin outcome the fraction of successful searches is
bounded by the fraction of correct derived decisions, hence by $7/12$.
Integrate only the original search indicators. Measurability of the
derived decisions is unnecessary.

\subsection{Packing the blocks}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:lower}]
We have proved that more than $hr/4$ decision rounds are needed whenever
\begin{equation}\label{eq:pack}
 h s_{\rm b}\le n,\qquad s_{\rm b}=128 C_a r^3 L_2,\qquad
 s_{\rm b}(2048r^2)^{h-1}\le M.
\end{equation}
For $M\ge n$ choose
\[
 h_{\max}=\left\lfloor\frac{n}{256 C_a\,16^3 L_2}\right\rfloor,\qquad
 h=\max\{1,\min\{h_{\max},\floor{b/(1024\ell)}\}\}.
\]
Take the largest multiple of four $r\ge16$ with $hs_{\rm b}\le n$.
Such an $r$ exists for large $n$. Since $r+4\le5r/4$ we have
$hs_{\rm b}>64n/125$ and $r=\Theta_a((n/(hL_2))^{1/3})$. Also
$h=\Theta_a(b/\ell)$, since $b\le n/L_2$, $h_{\max}=\Theta_a(n/L_2)$
and $b/\ell$ is bounded below by a positive constant.

For $h=1$ the range fits immediately. If $h\ge2$, then $b\ge2048\ell$
and $\log_2 n\le b/2$ for large $n$. Indeed, for $b\le\sqrt n$ we have
$\ell\ge(\log_2 n)/3$, and for larger $b$ the conclusion is immediate.
If $h=h_{\max}$ then $r^3\le4\cdot16^3$. Otherwise $h\ge b/(2048\ell)$
and $r^3\le2048\ell n/(bL_2)$. Both give $\log_2 K\le40\ell$, using
$\log_2\ell\le\ell$ and $n/(bL_2)\le2^\ell$. Consequently
\[
 \log_2(s_{\rm b}K^{h-1})\le\log_2 n+40h\ell
 \le b/2+40b/1024\le\log_2 M .
\]
Substitution in $hr/4$ gives the asserted interpolation. At $r=16$ and
$h=\floor{n/(128 C_a\,16^3L_2)}$, $K=2^{19}$, so
$\ceil{\log_2 s_{\rm b}}+19(h-1)$ bits in the logarithmic range budget
suffice for the near-linear lower bound. Finally, for
$128 C_a\,16^3 L_2\le M\le n$ take one block and the largest permitted
$r$ with $s_{\rm b}\le M$. Maximality gives $r=\Theta_a((M/L_2)^{1/3})$,
as required.
\end{proof}

\subsection{Recovering the parts of the hard instances}\label{sec:recover}
On this family the round bound is sharp. With the blocks and parameters
public, all the ordered parts can be recovered in $O(hr)$ rounds,
deterministically at width $O(n^2)$ or with probability at least $0.99$
at width $n$. In particular these algorithms find the minimum and a
minimizer. The unused elements are free to vary.

Keep earlier blocks at their recovered last parts and later ones empty.
If the first $i-1$ parts of the current block have been identified, let
$U$ be what remains, with $i<r$. Taking all of $U$ can hide the next
boundary. In the other parity chain a start at $i-1$, when available,
can gain $m-2\tau>0$ over a start at $i+1$. Instead take a subset
$X\subseteq U$ with
\[
 5m/8\le x_t=|X\cap P_t|\le7m/8\qquad(i\le t\le r).
\]
Read its value and the values obtained by toggling each element of $U$.

For all these queries the winning supports start at $i$ and $i+1$,
using $\star$ in place of a regular suffix of length one. To see this,
compare scores (counts minus prices) in each parity. Among regular starts
the earliest one in $U$ wins. Moving it two places to the left adds at
most $7m/8+1$ to the count at a cost $2\tau$, and further moves to the
left add nothing. Moving to the right loses at least $5m/8-1$ per
omitted part and saves only $\tau$. A regular suffix in $U$ of length
at least two beats $\star$ by at least
$5m/8-1-2\tau+\sigma_{\rm b}-\gamma$ and beats zero. These margins
exceed $T_j/A_j$ by \eqref{eq:mass}, so the odd continuation cannot
reverse the comparisons. In the even chain $\star$ beats a length-one
regular suffix by $\tau+\gamma-\sigma_{\rm b}>0$ and has positive score.
Consequently
\[
 F_j(X+e,\varnothing)-F_j(X-e,\varnothing)=
 \begin{cases}0&e\in P_i,\\-A_j&e\in U\setminus P_i.\end{cases}
\]
Here $X+e=X\cup\{e\}$ and $X-e=X\setminus\{e\}$.

Independent inclusion with probability $3/4$ meets the count condition
except with probability at most $2r\exp(-m/32)$ by Hoeffding's inequality.
For the chosen $g$ a union bound over at most $n$ steps suffices.
Two rounds of width $n$ per step accommodate the toggles and the base
value. Abort on an invalid part size. For a deterministic choice, use
all $O(n)$ outcomes of a pairwise independent sampler at once.
Specifically take a uniform vector in $\mathbb F_4^d$ for the least $d$
with $(4^d-1)/3\ge n$, and include an element when its assigned linear
form is nonzero, using pairwise nonproportional nonzero forms.
The probability of a bad count anywhere is at most $12r/m<1/2$
by Chebyshev's inequality. A strict majority of the outcomes therefore
identify exactly $P_i$. After $r-1$ steps the last part is known.
Lemma~\ref{lem:block} justifies continuing to the next block. One
final evaluation gives the minimum.

\section{Minimization with an unknown partition}\label{sec:partition}

The construction in Section~\ref{sec:blocks} has $hr$ hidden parts, plus
at most one part of unused elements. Its formulas tell us how to recognize
the last part of a block. We now discard those formulas. We know only that
permutations within each of $p$ unknown parts preserve $f$. Even the
number $p$ need not be supplied.

If the parts were known, we could contract them and solve one problem on
$p$ elements. Indeed, the union of the minimizers is invariant under every
symmetry of $f$ and hence is a union of parts \cite[Lemma~2]{CCK}.
There is a difficulty in doing this with a guessed partition. A minimum
over unions of its classes provides an upper bound, with no immediate
lower bound on a set that splits a class. We will either extend a dual
certificate to all sets or find two elements that cannot belong to the
same part.

\subsection{Testing a certificate by cyclic orders}

Let $\mathcal C$ be any partition into $q$ nonempty classes. Its
classes may split hidden parts. Define the normalized quotient
\[
 g(I)=f\Big(\bigcup_{C\in I} C\Big)-f(\varnothing)
       \qquad (I\subseteq\mathcal C).
\]
It is submodular since expansion preserves both lattice operations.
For an order $\pi$ of the classes, let $b^\pi_C$ be the marginal of $C$
after its predecessors in that order. We use the following output of
Schrijver's algorithm \cite[\S\S3--5]{Schrijver}. It gives a set $I_0$
and a convex combination of at most $q$ greedy vectors such that
\begin{equation}\label{eq:dual}
 x=\sum_{\pi}\lambda_\pi b^\pi,\qquad
 g(I_0)=\sum_{C\in\mathcal C}\min(0,x_C).
\end{equation}
In the terminating case of that algorithm, $I_0$ is a prefix in every
order of positive weight and contains the negative coordinates of $x$
and no positive ones. This gives the equality. The algorithm keeps the
orders throughout, so finding a decomposition incurs no further queries.

For each such order and class $C$, denote by $A$ the union of the classes
before $C$. Fix a cyclic ordering of $C$. For each length $0\le k\le |C|$
read
\[
 f(A\cup I)\qquad\text{for every cyclic interval $I$ of length $k$ in $C$}.
\]
Test whether the replies at each fixed $(A,C,k)$ agree. All tests for all
orders use one batch.

\begin{lemma}[Lifting a quotient certificate]\label{lem:cyclic}
If all tests pass, $\bigcup_{C\in I_0} C$ minimizes $f$. If a test fails,
two of its queries with different values are related by a transposition
inside a class.
\end{lemma}
\begin{proof}
For a fixed order $\pi$, expand each class into a linear order of its
elements. The resulting greedy vector $y$ satisfies
$y(S)\le f(S)-f(\varnothing)$ for every $S$ by diminishing returns.
Average over uniform cyclic rotations within each class. The contribution
of an element at rank $k$ in $C$ is the difference of two consecutive
prefix values. When the tests pass this depends only on $k$ for that
$(A,C)$. Each element takes each rank once, so its average is
$b^\pi_C/|C|$ by telescoping. Averaging also over \eqref{eq:dual} gives
\[
 f(S)-f(\varnothing)\ \ge\
 \sum_{C\in\mathcal C} x_C \frac{|S\cap C|}{|C|}
 \ \ge\ \sum_{C\in\mathcal C}\min(0,x_C)=g(I_0).
\]
Only the individual interval queries were needed, since earlier classes
are already present in full. On failure the length is strictly between
zero and $|C|$. Two adjacent intervals around the cycle have different
values and differ by exchanging their endpoints.
\end{proof}

\subsection{Learning representatives from failed tests}\label{sec:represent}

The lifting argument works for \emph{every} guessed partition. This
allows us to separate two tasks. We learn a growing list of elements
known to belong to distinct parts. We can be wrong about the assignment
of all the other elements, provided the representatives themselves have
distinct classes.

A witness against $a,b$ is a set $S$ with $f(S)\ne f((a\,b)S)$,
where $(a\,b)$ exchanges the labels $a,b$. Such a pair is necessarily
in different hidden parts. Keep representatives $a_1,\ldots,a_q$ and
one witness for each pair, starting with one arbitrary representative.
We say that $z$ is excluded from $a_i$ if we have found a witness
against $z,a_i$.

\begin{lemma}[Assigning elements]\label{lem:parts}
One batch of $O(n)$ queries per new pair of representatives suffices
to exclude every element from all but at most one representative.
If a certificate test then fails inside a class, a constant number of
further batches of $O(n)$ queries finds an element excluded from
every representative.
\end{lemma}
\begin{proof}
For a new pair $a,b$, write the witness sets as $D+a,D+b$, where
$D$ contains neither $a$ nor $b$. If $z\notin D$ is distinct from
$a,b$, read $f(D+z)$. It differs from at least one of the two known
values. If $z\in D$, read $f((D-z)+a+b)$. A difference from the
value at $D+a$ excludes $z$ from $b$, and a difference from the
value at $D+b$ excludes it from $a$. In both cases we have an actual
transposition witness. The representatives already exclude each other.
These comparisons for all new pairs can be made simultaneously.
Keep exclusions and their witnesses permanently.

If any elements have no remaining choice, add just one of them
as a representative and process its new pairs before assigning again.
Several such elements could belong to the same new part.

When each element has one choice, make those assignments. Each
representative is assigned to itself. A failed test yields, possibly
after a batch along a path of exchanges, unequal replies related by
a transposition $(u\,v)$ inside the
class of some representative $a$. If $a$ is an endpoint, the other
endpoint can be added. Otherwise use
\[
 (u\,v)=(a\,u)(a\,v)(a\,u).
\]
The two intermediate sets in this path are known. Query them together.
One step changes the value, excluding its other endpoint from $a$ as
well. This gives all witnesses required to add that endpoint.
\end{proof}

For example, let $f(S)=|S|+{\bf1}\{b\in S\}$ and $D=\{z\}$ with
$a,b,z$ distinct. Comparing $D+z$ to $D+a$ would falsely separate
$z$ from $a$. The inside rule compares $\{a,b\}$ with $\{z,a\}$
and $\{z,b\}$ and excludes $z$ only from $b$.

\begin{proof}[Deterministic part of Theorem~\ref{thm:partition}]
Whenever the assignment succeeds, solve the quotient and test the
certificate by Lemma~\ref{lem:cyclic}. On failure apply
Lemma~\ref{lem:parts} and restart. The number of representatives
increases on each restart and is at most $p$. At $p$ representatives
every element has its own type represented, so the assignment is
correct and every test passes. We may stop earlier. Over the entire
run the pair comparisons cost $O(np^2)$ queries and $O(p)$ rounds.

Schrijver's algorithm on $q$ elements uses at most $q^6$ iterations
\cite[pp.~351--352]{Schrijver}. In Case~2 of an iteration it generates
at most $q$ new orders by moving each element of a known interval
in turn just before its left endpoint. All their prefix values
can be requested together in $O(q^2)$ queries. The linear algebra, choice
of step and reduction of the convex combination use these greedy vectors
and the stored ones. Including initialization this costs $O(q^6)$ rounds
and $O(q^8)$ queries. The tests cost $O(q\sum_C |C|^2)$ queries per solve.
Summing yields $O(p^7)$ rounds and $O(p^9+n^2p^2)$ queries. The only
additional operations on oracle values are normalization and equality
tests. The local computation is polynomial in the exact arithmetic model,
with polynomial bit time for rational replies. To see the bit bound,
keep the affinely independent representation in Schrijver's algorithm.
For each fixed basis, the coefficients are affine functions of $x$.
The exchange direction is decomposed using greedy vectors for known
orders. By the determinant bound the coefficients in both computations
have polynomial bit length in $q$ and the reply length. The step is
the smaller of a multiple of one current weight and the amount that
zeros a coordinate. Thus on the chosen branch the update of $x$ is
affine with polynomial-size rational data. Clearing their denominators
in common increases the bit length by at most a polynomial per step.
Removing dependencies preserves $x$.

To recover all minimizers, solve in parallel also the problems obtained
by fixing each possible pattern from Section~\ref{sec:ring}. Remove fixed
coordinates from the ground set, adjoining the fixed presences on every
query. The residual parts are the nonempty traces of the old parts, so
their number cannot increase. Empty ground sets need just one evaluation.
A pattern occurs in a minimizer exactly when its constrained minimum
equals the unrestricted one. The reconstruction identity now gives the
claimed representation.
\end{proof}

\subsection{Linear dependence on the ground set size}\label{sec:rare}

For a randomized test it suffices to lift the certificate at one fixed
minimizer. There is a difficulty even for a single exceptional element.
On a class of size $m$, consider
\[
 h(T)=m\,{\bf1}\{T\setminus\{v\}\ne\varnothing\}-|T|.
\]
This submodular function differs from the corresponding cardinality
function $m\,{\bf1}\{T\ne\varnothing\}-|T|$ only at its unique minimizer
$\{v\}$. A random prefix chain detects the difference with probability
$1/m$. We will read every singleton and its complement. In the proof
this lets us move the first member of \emph{any} test set to the front
of a random order, even though we do not know that member.

\begin{lemma}[Moving the first selected position]\label{lem:move}
Let $y_1\ge\cdots\ge y_m$ be real. For a uniform $s$-subset
$J=\{j_1<\cdots<j_s\}$ of $[m]$, with $1\le s\le m/2$ and
$\alpha=s/m$,
\[
 \Pr\left\{y_1+\sum_{i=2}^s y_{j_i}\ge
                   \alpha\sum_{j=1}^m y_j\right\}\ge 1/4096.
\]
\end{lemma}
\begin{proof}
The ordinary sum over $J$ need not have such a bound. For comparison,
Alon, Huang and Sudakov \cite[Theorem~1.2]{AHS} give the sharp lower
bound $\alpha$ for the ordinary centered sum when $m\ge33s^2$.
The extra choice in our sum lets us truncate its upper tail.

Set $k=\floor{1/(2\alpha)}$, so $1/(4\alpha)\le k\le1/(2\alpha)$.
Clip the entries to $[y_{m-k+1},y_k]$, obtaining $w_1,\ldots,w_m$.
With probability at least $1-(k-1)\alpha\ge1/2$, $J$ avoids the last
$k-1$ positions. On this event
\begin{align*}
 y_1+\sum_{i=2}^s y_{j_i}&\ge \sum_{j\in J}w_j+(y_1-y_k),\\
 \alpha\sum_j y_j&\le\alpha\sum_j w_j+\alpha(k-1)(y_1-y_k).
\end{align*}
It thus suffices that the clipped sum is at least its mean.
Conditioning on avoidance can only increase this probability. Indeed
replace the sampled positions in the last $k-1$ by uniformly chosen
unused positions outside them. The result is uniform under avoidance
by symmetry, and its sum cannot decrease.

Write $z_i=w_i-\overline w$, where $\overline w$ is the mean,
$U=\sum_i z_i^2$, $V_4=\sum_i z_i^4$ and $Z=\sum_{i\in J}z_i$
for the original unconditioned draw. If $U=0$ we are done.
Both extremes occur at least $k$ times, so $V_4\le U^2/k$.
Let $p_i$ be the inclusion probability of $i$ specified positions,
zero for $i>s$. Expanding by equal indices and using $\sum_i z_i=0$ gives
\begin{align*}
 \E Z^2&=(p_1-p_2)U\ge\alpha U/2,\\
 \E Z^4&=(p_1-7p_2+12p_3-6p_4)V_4+3(p_2-2p_3+p_4)U^2\\
 &\le 26\alpha V_4+12\alpha^2 U^2\le116\alpha^2 U^2 ,
\end{align*}
since $p_i\le\alpha^i$. As $\E Z=0$, Cauchy--Schwarz on the positive
part followed by interpolation gives
\[
 \Pr(Z\ge0)\ge\frac{(\E|Z|)^2}{4\E Z^2}
 \ge\frac{(\E Z^2)^2}{4\E Z^4}\ge\frac1{1856}.
\]
Multiplication by the avoidance probability proves the claim.
\end{proof}

\begin{proof}[Randomized part of Theorem~\ref{thm:partition}]
Keep the representatives and the quotient algorithm. For each
certificate order $\pi$ and class $C$ with predecessor union $A$,
write $h(T)=f(A\cup T)-f(A)$ on $C$ and $m=|C|$, so $h(C)=b_C^\pi$.
Test for equality of $h$ on queried sets of equal size in this class
and context. Use one batch for all the following sets.
\begin{itemize}
\item Read every singleton and its complement in $C$.
\item Fix an order of $C$. Read all its prefixes, and for each pair of
adjacent positions also read the one prefix changed by swapping them.
\item Read all prefixes of $B_q=2^{16}\ceil{\log_2(q+1)}$ fresh independent
uniform permutations of $C$.
\end{itemize}
If any test fails, pass from one unequal set to the other by exchanging
elements of their differences in pairs. One batch along this path gives
a transposition witness. Apply Lemma~\ref{lem:parts}. As before, the
number of representatives increases even on an unlucky run. If all
tests pass, return the expanded quotient solution.

To analyze acceptance, fix one global minimizer $S$ before the algorithm
starts. Conditional on the history just before the batch, let $y_i$ be
the successive increments of $h$ in the fixed order. If the deterministic
tests pass, these increments are nonincreasing. Indeed the two possible
next elements at any prefix of length $i-1$ in the adjacent swap test
have the same marginal there. Adding one can only decrease the marginal
of the other. If the random tests also pass, each sampled order has
exactly the same sequence of increments.

Put $T=S\cap C$ and $s=|T|$. We seek
\begin{equation}\label{eq:samplelift}
 h(T)\ge (s/m)h(C).
\end{equation}
This holds at $s=0,m$. For $1\le s\le m/2$, the positions of $T$ in a
fresh order are a uniform $s$-subset. In the analysis move the first
element of $T$ to the front. Its marginal becomes $y_1$ by the singleton
test. The predecessor sets of all later elements of $T$ are unchanged.
The greedy inequality for this modified order gives
\[
 h(T)\ge y_1+\sum_{i=2}^s y_{j_i}
\]
whenever the tests pass. By Lemma~\ref{lem:move} the right side reaches
the target with probability at least $1/4096$ in each fresh draw.
For $m/2<s<m$, use $h^*(U)=h(C\setminus U)-h(C)$ and $C\setminus T$.
This function is submodular. Reversing each order gives profile
$-y_m,\ldots,-y_1$ for $h^*$, and its singleton values have been read.
The resulting inequality for $h^*$ is exactly \eqref{eq:samplelift}.

If \eqref{eq:samplelift} holds in every context, diminishing returns
along each class order and then \eqref{eq:dual} give
\[
 f(S)-f(\varnothing)
 \ge\sum_\pi\lambda_\pi\sum_{C\in\mathcal C}
      \big(f(A_{\pi,C}\cup(S\cap C))-f(A_{\pi,C})\big)
 \ge\sum_C x_C |S\cap C|/|C|\ge g(I_0),
\]
where $A_{\pi,C}$ is the full predecessor union. This proves optimality.
For fixed prior history, passing all tests despite a false inequality
requires missing every favorable draw for that context. We never
condition on the random replies agreeing. There are at most $q^2$
contexts at stage $q$ and at most one visit to each $q$. The total
error for exact draws is bounded by
\[
 \sum_{q\ge1}q^2 e^{-B_q/4096}
 \le\sum_{q\ge1}(q+1)^{-14}<0.001 .
\]

The tests cost $O(qnB_q)$ queries per solve. Summing over $q\le p$
and including representative comparisons and quotient solves gives
$O(p^9+np^2\log(p+1))$ queries in $O(p^7)$ rounds. To generate
permutations with bounded random bits, draw each successive index in
a range of size $a$ by rejection from $\ceil{\log_2 a}$ bits. Cap the
attempts per index at a sufficiently large constant times
$\ceil{\log_2(n+2)}$ and abort on exhaustion. Since there are
polynomially many draws and each attempt succeeds with probability at
least $1/2$, the additional failure probability is less than $0.005$.
\end{proof}

\section{Limits of the suffix construction}\label{sec:limits}
\subsection{A deterministic balance window}
Could different prices for the regular states reduce the cost per block
to order $r^2$? A necessary inequality already arises in the last block,
where no later element has to be hidden.

\begin{proposition}[Arbitrary regular prices]\label{prop:barrier}
Use a terminal block with bit zero, even $r$, part size $m$, the same
supports and parity chains, and a common integer special price
$0\le\sigma_{\rm b}\le m/2$. Allow arbitrary regular prices, dropping the
common shift and scaling. Suppose the double special value $2\sigma_{\rm b}-m$
is globally minimal. Suppose further that deleting the special states and
all starts after the first $k$ gives exact replies on every count vector
within $\delta$ of some common center in each coordinate. For integers
$2\le k<r$ and $1\le\delta\le m/2$ we have
\begin{equation}\label{eq:obstruction}
 (k-1)m\ge4(r-k)\delta,\qquad
 m\ge(4r-6)\delta\quad\text{if }k=2 .
\end{equation}
\end{proposition}
\begin{proof}
Take $x_r=\sigma_{\rm b}+\delta$ and $x_j=c=\max(0,\sigma_{\rm b}-\delta)$
for $j<r$. These counts lie in $[0,m]$ and are balanced around $\sigma_{\rm b}$.
The special score is $\delta>0$ in both chains. At bit zero the two score
maximizations separate. Restriction can only lower each maximum, so equality
forces a retained regular winner on each side. Their lengths $l,u$ lie in
$[r-k+1,r]$, with prices at most $\sigma_{\rm b}+(l-1)c$ and
$\sigma_{\rm b}+(u-1)c$, respectively. Minimizing their joint cost over $X$
as in Lemma~\ref{lem:block} gives
\[
 2\sigma_{\rm b}-m\le2\sigma_{\rm b}+(l+u-2)c-\min(l,u)m.
\]
Since $\min(l,u)\ge2$ this forces $c>0$. Using $c\le m/2-\delta$ yields
$2(l+u-2)\delta\le |l-u|m$. Now $|l-u|\le k-1$ and $l+u-2\ge2(r-k)$.
For $k=2$ the lengths are precisely $r,r-1$, giving the stronger inequality.
\end{proof}

With a uniform window $\delta\gtrsim\sqrt{m\log n}$ and a constant number
of exposed parts per round, \eqref{eq:obstruction} forces
$m=\Omega(r^2\log n)$, hence $\Omega(r^3\log n)$ elements per block.
This limitation concerns those supports and that sufficient condition for
transcript agreement. Other ways to conceal a continuation remain possible.
Lower bounds for general convex functions also need not hold for the
particular class of Lov\'asz extensions in Section~\ref{sec:prefix}.

\subsection{What a bounded prefix can hide}\label{sec:prefixlim}

The preceding argument tests one particular rule for answering queries.
We next allow \emph{any} rule based on a bounded prefix. It need only
succeed with constant probability on a whole batch. The resulting
restriction on the number of parts will also hold when the blocks have
different sizes and prices.

Fix an integer $k\ge1$. In block $j$ allow an even number
$r_j\ge\max(16,8k)$ of parts of even size $m_j\ge64$, an arbitrary
integer scale $A_j\ge1$, arbitrary integer regular prices, and a common
integer special price $0\le\sigma_j\le m_j/2$. Use \eqref{eq:rec} with
the same supports, parity chains and three branches. Replace $g/2$ by
$d_j=m_j-2\sigma_j$ and use
\[
 s_j=r_jm_j,\qquad W_j(Y)=\sum_{i>j}A_i|Y_i|,\qquad
 T_j=\sum_{i>j}A_i s_i .
\]
All parameters and block locations are public, with $\sum_j s_j\le n$.
As in Lemma~\ref{lem:block}, require for every tail $Y$ and either bit
\begin{equation}\label{eq:conditional}
 F_j(P_{r_j},Y)=F_{j+1}(Y)<F_j(X,Y)\qquad(X\ne P_{r_j}),
\end{equation}
and assume $F_1\le M$. The marginal and submodularity arguments of that
lemma still apply, since they use only the slopes and the order of the
supports.

\intro{Prefix information}
At the first exposure of each block, for the zero bit, require the
following property. Fix all later partitions. For every fixed batch of
$n$ queries to $F_j$, a simulator given that batch, the first $k$ ordered
parts of a uniform current partition and even the entire later instance
can reproduce the vector of exact replies with probability at least $2/3$.
The probability is over the current partition and any independent private
coins. The simulator receives no other information about that partition.
The requirement concerns $F_j$ itself, before any substitution into earlier
blocks. Section~\ref{sec:blocks} satisfies it with $k=2$ by the first
batch of its simulation.

\begin{theorem}[Limits of simulation from a bounded prefix]\label{thm:limits}
Under these assumptions, for sufficiently large $n$,
\[
 \sum_j r_j =
 \begin{cases}
 O_k\big((n/L_2)^{1/3}(b/\ell)^{2/3}\big),&M\ge n,\\
 O_k\big((M/L_2)^{1/3}\big),&M\le n ,
 \end{cases}
\]
with the notation of Theorem~\ref{thm:lower}. Moreover, the minimum and
a minimizer of any such instance can be found with probability at least
$0.99$ in $O(\sum_j r_j)$ rounds of width $O(n\log n)$. This algorithm
requires \eqref{eq:conditional} but no simulation hypothesis.
\end{theorem}

In particular, at width $n^a$ for any fixed $a>1$ and $k=2$, these
bounds match the rates forced by the instances of
Theorem~\ref{thm:lower} in its two ranges, up to constants. The recovery
algorithm here uses $O(n\log n)$ queries per round. At width $n$ the
matching assertion in Section~\ref{sec:recover} uses the specific prices
of that construction. No linear bound in the number of parts is inferred
for arbitrary partition submodular functions.

\begin{proof}
We first show that a simulator which sees few parts forces each part
to be large. Then we bound the mass of subsequent blocks by comparing
two choices of the tail.

\topic{An exchange invisible to the simulator}
Work in one block, omit $j$, let $G=F_{j+1}$ for bit zero and put
$H=m/2$. We have $0\le G(V_{\rm tail})\le T$: start at a minimizing
tail of value zero and add the remaining elements, using the marginal
bounds. Also $0\le G(\varnothing)\le Ad$ by testing the two zero states
at the empty query in \eqref{eq:conditional}.

Represent a uniform ordered partition by a random permutation into slots.
Exchange a designated slot of $P_{k+1}$ with one of $P_r$. The two
partitions have the same law and give identical data to the simulator.
Choose the batch by taking $n$ independent masks on the current block,
each selecting elements independently with probability $p$, and fix
the same tail $Y$ throughout. For a fixed pair of coupled partitions
let $\pi_p$ be the probability that one mask gives different replies.
It is independent of the initial permutation by relabeling. Use the same
simulator coins in both worlds. By the guarantee on each fixed batch,
both simulations succeed with probability at least $1/3$. Therefore
\begin{equation}\label{eq:swap}
 (1-\pi_p)^n\ge 1/3,\qquad \pi_p\le(\log 3)/n .
\end{equation}

Call a mask oriented if it selects the first designated element and omits
the second. On an oriented mask, every special support and every suffix
starting after $k+1$ gains one selected element in the exchange. All
remaining support counts are unchanged. Thus if \emph{any} minimizing
pair uses a gaining support, the reply strictly decreases.

\topic{A necessary inequality for agreement}
Suppose the mask is oriented, the replies agree and
\[
 x_r>\sigma+\max(0,G(Y)-W(Y))/A.
\]
Both special states beat zero in their respective chains. Consequently
a minimizing pair consists of two regular starts $u,v\le k+1$.
Put $l=r-u+1$, $l'=r-v+1$, $a_0=\min(l,l')$, and
$D_0=l+l'-2$. Write $\bar x$ for the average of the counts in the two
suffixes with the last part omitted from each, counting repetitions.
Comparing each winner to its special state gives
\[
 p_u+p_v\le 2\sigma+D_0\bar x+(G(Y)-T+W(Y))/A.
\]
For the same pair take the full tail and set the current query to the
intersection of the supports. By \eqref{eq:conditional},
$p_u+p_v\ge a_0m-d+G(V_{\rm tail})/A$. Hence
\begin{equation}\label{eq:pairtest}
 (a_0-1)m+\frac{G(V_{\rm tail})-G(Y)+T-W(Y)}{A}\le D_0\bar x .
\end{equation}
For the full tail this says
\[
 \bar x\ge H-\frac{|l-l'|m}{2D_0}\ge H-\frac{km}{3r},
\]
since $D_0\ge 2(r-k-1)\ge3r/2$.

\topic{The cost of hiding one exchange}
Take the full tail and
$\delta=\max(k/r,1/\sqrt m)\le1/8$, $p=1/2-\delta$.
For each start $u\le k+1$ the average of $x_u,\ldots,x_{r-1}$
has mean $pm$ and variance at most $m/[4(r-k-1)]$.
By Chebyshev's inequality the probability that any of these averages
exceeds $H-\delta m/2$ is at most
$(k+1)/(r-k-1)\le3/13$.
With probability at least $3/8-3/13$ all of them satisfy the bound
and the first designated element is selected.

Independently, the probability of omitting the second designated element
and having $H<x_r\le H+2\sqrt m$ is at least
$c\exp(-C m\delta^2)$ for absolute $c,C>0$. Indeed at probability $1/2$
the upper half above the midpoint has mass at least $1/4$ by the central
binomial coefficient bound $\binom{2t}{t}4^{-t}\le1/2$ for $t\ge1$.
The upper tail beyond $H+2\sqrt m$ has mass at most $1/16$, and
conditional on a count in the indicated interval the omission probability
is at least $1/4$. The likelihood ratio for a mask of count $x$ there is
\[
 (1-4\delta^2)^{m/2}
 \left(\frac{1-2\delta}{1+2\delta}\right)^{x-H}
 \ge \exp(-4m\delta^2-16\delta\sqrt m).
\]
Here $\log(1-z)\ge-2z$ for $0\le z\le1/2$.
On the joint event, agreement contradicts the full-tail inequality for
$\bar x$. Equation~\eqref{eq:swap} therefore implies
\begin{equation}\label{eq:sizeforced}
 m=\Omega\big((r/k)^2\log n\big).
\end{equation}

\topic{The cost of the continuation}
Set $e=m/(16r)$. First take the full tail with $pm=\sigma+e/2$.
With positive probability there is an oriented mask giving agreement,
with $x_r>\sigma$ and every average from $u\le k+1$ through $r-1$
at most $\sigma+e$. In fact $p(1-p)=\Omega(1/r)$, and conditional on
orientation the remaining indicators are still independent. Fixing the
two bits changes each relevant mean by at most one. By
\eqref{eq:sizeforced}, $e/\sqrt m\to\infty$ uniformly for fixed $k$,
so Chebyshev gives conditional probability $1-o(1)$ for the count
bounds. Also $(\log 3)/n=o(1/r)$ since $rm\le n$ and $m\to\infty$.
Thus \eqref{eq:swap} leaves such a mask.
It follows that $H-km/(3r)\le\sigma+e$, whence $d<2km/r$.

Now take the empty tail with $pm=m-\sigma+e/2$. This probability is
bounded away from zero and one by the bound on $d$.
The same argument gives agreement with $x_r>m-\sigma$ and
$\bar x\le m-\sigma+e$. Since $G(\varnothing)\le Ad$, the special
states again beat zero. Apply \eqref{eq:pairtest} to this new pair to get
\[
 T/A\le d+|l-l'|m/2+D_0(d/2+e)
 \le rd+km/2+2re <3km .
\]
Finally take the full tail with $p=3/4$. With positive probability we
have orientation, agreement, $x_r>H$ and at least $(r-k)m/8$ omissions
in the common suffix $P_{k+1}\cup\cdots\cup P_r$, by the same concentration
argument. The winning pair covers that suffix twice. Each omission
there costs $A$ above its minimum over the current set, which is at least
$G(V_{\rm tail})$. In particular $M\ge A_1s_1/16$ in the first block.

\topic{Packing unequal blocks}
Write $B_j=A_js_j$. We have proved
\[
 s_j=\Omega_k(r_j^3 L_2),\qquad B_1\le16M,\qquad
 B_{j+1}\le T_j< (3k/r_j) B_j\le 3B_j/8 .
\]
For $M\le n$, sum $r_j=O_k((B_j/L_2)^{1/3})$ geometrically.
For $M\ge n$, these inequalities give
$\sum r_j^3=O_k(n/L_2)$ and $\sum\log_2 r_j=O_k(\log_2 M)$.
For the latter, telescope $\log_2(B_j/B_{j+1})\ge\log_2(r_j/(3k))$
and use $B_h\ge r_h$. The cube bound also bounds the sum of logarithms,
so $\sum\log_2 r_j=O_k(b)$. Set $z=n/(bL_2)\ge1$ and
$R=(z\ell)^{1/3}$. For $r_j\le R$ use
$r_j/\log_2 r_j=O(R/\ell)$ by monotonicity on $[16,R]$ and
$\log_2(2+R)=\Omega(\ell)$. For $r_j>R$ use $r_j\le r_j^3/R^2$.
This gives $\sum r_j=O_k(bR/\ell+n/(L_2R^2))$ as claimed.

\topic{Recovering the last part}
Use the actual bit. Write $G$ for the actual child. For the full tail,
$G(V_{\rm tail})$ can exceed $T$ by at most one, by the same marginal
argument starting from the optimum. Fix earlier blocks at their recovered
last parts, so the oracle returns the present block's value by
\eqref{eq:conditional}. Fix the later blocks full. Keep a pool $U$
initially equal to the current block and always containing $P_r$.
For a fair random subset $X$ of $U$ query all $X-i$ for $i\in X$.
Discard each $i$ whose deletion value is strictly smaller than another
deletion value in this sample. No element of $P_r$ is discarded:
replacing an earlier element by a last-part element can only increase
support counts and thus can only decrease the value.

Let $q=|U|-m\ge2$ and fix an element $i$ of the earliest remaining
part. With probability bounded below by an absolute constant,
\[
 x_r>H+2,\qquad i\in X,\qquad |X\setminus P_r|\le q/2.
\]
Indeed the first probability is at least $1/2-3/\sqrt{m+1}$,
since the central mass is at most $1/\sqrt{m+1}$ by induction on
even $m$ (its ratio from $m$ to $m+2$ is $(m+1)/(m+2)$).
The last two conditions together have probability at least $1/8$.
Given $i\in X$, at most $\floor{q/2}-1$ of the other $q-1$
outsiders may be selected. By symmetry this has probability $1/2$
for even $q$ and at least $1/4$ for odd $q\ge3$.
Both chains then prefer the special state to zero even after deleting
one selected last-part element. That deletion therefore raises the
value by exactly $A$. A pair covering all of $U$ twice would cost at least
$F_j(U,V_{\rm tail})+A(|U|-|X|)$, strictly above the double special
cost $G(V_{\rm tail})+A|X\mathbin{\triangle}P_r|$, since
$|U|-|X|\ge |X\mathbin{\triangle}P_r|$. Some winning support thus
misses $i$. Deleting $i$ raises the cost by at most zero when evaluated
at that pair, and $i$ is discarded.

Take a sufficiently large constant times $\log(n+2)$ independent samples
in the same round and combine their discards. A union bound over at most
$n$ stages and $n$ elements per stage gives success at least $0.99$.
On success each stage with $q\ge2$ removes the entire earliest remaining
part. For $q=1$ test all single deletions of $U$ in one batch and take
the unique best by \eqref{eq:conditional}. For $q=0$ the part is known.
Cap each block at $r_j$ rounds and evaluate the recovered set once at the end.
Unused elements may be omitted.
\end{proof}

\subsection{The fixed-range regime}
A growing lower bound cannot hold for all fixed $M$ at arbitrary polynomial
width. For completeness we give the two-round method of
\cite[\S3]{CGJS23} with an arbitrary empty-set offset. For every $S$ of
size at most $2M$ query $S$ and all $S+i$ together. Form $A(S)$ by
adjoining every element with nonpositive marginal at $S$. In a second
round read all $A(S)$ and return a cheapest one.

Let $X$ be the union of all minimizers, itself minimizing. Starting with
the empty set, add any element of $X$ with strictly positive marginal
until no such element remains. At most $2M$ elements are added since the
cost rises by at least one each time. At this $S\subseteq X$ every missing
element of $X$ is in $A(S)$. Each element outside $X$ has strictly positive
marginal at $X$ by maximality and thus at $S$ by diminishing returns.
Hence $A(S)=X$. The query count $n^{O(M+1)}$ is polynomial for fixed $M$,
with a degree depending on $M$.

\section{Scope of the verification}\label{sec:checks}
The \href{https://github.com/zxcipo753/exact-parallel-submodular-minimization}{companion repository}
contains source material for the range bounds. We distinguish the
formal proofs, the finite tests in the accompanying script and the
arguments in this paper.

\intro{Formal proofs}
Lean~4 proves both rates of Theorem~\ref{thm:lower}, including the
weighted construction, concentration, adaptive simulation and packing.
It allows arbitrary coin spaces with measurable success events, and
includes the public shift for normalized signed inputs and the extra
round for search. The packing proof chooses its block count with
different absolute constants. It certifies the asymptotic bounds.

For Theorem~\ref{thm:upper}, the formal results include the reconstruction
identity, restriction given accurate witnesses, corrected rounding,
prefix decoding given an objective gap against a specified vertex,
and selected analytic identities. The formalization does not assemble
the pinned quotient and padding, construct the accurate points, or
verify the phase loop and its $D^2$ cap. The proofs of the uniform bit algorithm, its probability
and cost bounds, and the results on recovery, hidden partitions and
limits of simulation are analytic.

\intro{Finite checks}
On three elements the script enumerates the submodular tables with
empty value zero and other entries in $\{-1,0,1\}$. It checks pins,
implications and supporting inequalities, the latter against one
comparison point per tested choice of slopes and order. In composed
tests, enumeration provides admissible, sometimes inexact, inputs
to the decoder. The script compares the resulting family with the
full argmin. It also checks quotient certificates and representative
assignments on small examples.

The continuous tests include exact moment identities, numerical
derivatives and scalar searches, some restricted to the diagonal of
two-element objectives and others on synthetic objectives. Numerical
search gives upper bounds on minima. These runs do not certify
optimality or simulate the asymptotic sampling schedule. For the
suffix chains, the balanced queries in the shuffled experiment are
near the empty or full set. Separate tests use prescribed interior
counts, including ties and synthetic continuation costs. The script
also tests recovery by single-element changes. For the sampling
argument it checks both moment identities and the effect of moving
the first selected position by direct subset enumeration on small
populations. The general results do not rely
on these experiments.

\par\bigskip
\appendix
\renewcommand{\thesection}{A\arabic{section}}
\renewcommand{\theHsection}{appendix.\arabic{section}}
\setcounter{equation}{0}
\renewcommand{\theequation}{A\arabic{equation}}
\renewcommand{\theHequation}{appendix.\arabic{equation}}
\phantomsection\label{app:start}
\pdfbookmark[1]{Appendix A. Proof of the continuous step}{proofappendix}
\section*{Appendix A. Proof of the continuous step}

We prove Lemma~\ref{lem:continuous} using only the value interface of
Section~\ref{sec:ring}. A single batch can be reused near its sampling center. As
the search narrows, we change coordinates so that the next useful neighborhood
still has a controlled size. Section~\ref{sec:A1} justifies these changes.
Section~\ref{sec:A2} bounds the number of failed local searches in terms of a
signed sum. Sections \ref{sec:A3} and \ref{sec:A4} control that sum by choosing a
price before each prediction. Section~\ref{sec:A5} constructs the batches and
implements the local computations with bounded words.

\section{One Gaussian solve at each doubling}\label{sec:A1}

Throughout the appendix $d=n$, $L=\log(d+2)$ and $p$ is the global objective of
Section~\ref{sec:ring}. The physical frame $(x,R)$ represents the law of $x+RW$
for a standard Gaussian $W$. A chart expresses other means and covariance factors
relative to this frame. At each inverse temperature we change the physical frame
just once, after solving a bounded problem in the chart. A second Gaussian
experiment helps choose the queries during the solve. Its covariance is separate
from $RR^\top$.

\subsection{Scales and order of the batches}\label{sec:A1.1}

Take the least positive integer $k_0$ with
$k_0^4\ge65536+\lceil\log_2((d+2)^{16})\rceil$, and set $\lambda=k_0^4$,
$\nu=2^\lambda$, $d_0=\lceil\sqrt d\rceil$. Then $\lambda=\Theta(L)$ and
$2^{65536}(d+2)^{16}\le \nu\le (2^{65537}(d+2)^{16})^2$. Indeed $k_0\ge17$ and
$(17/16)^4<2$. Integer doubling and comparisons suffice. The fractional powers of
$\lambda$ used below are integer powers of $k_0$.
\begin{equation}\label{eq:A1}
 \begin{aligned}
 H&=d_0\lambda^{5/4}, &H_x&=\sqrt\lambda\,H, &r&=1/1024,\\
 \theta&=r/(4H), & N&=128\lambda, & \rho&=1/64,\\
 \eta&=\rho/(4N^2), &B&=2^{16}\lambda^{3/2}, & L_0&=128\sqrt\lambda,\\
 N_{\mathrm{acc}}&=2^{22}\lambda H, &T&=2^{70}\lambda H, & k_{\mathrm{rep}}&=16\lambda,\\
 \alpha_0 &=1/8, &\beta&=512.&&
 \end{aligned}
\end{equation}

In particular $\eta=2^{-22}\lambda^{-2}$, $N_{\mathrm{acc}}=1024\lambda/\theta$
and $T<\nu^4$. Here $\alpha_0$ is the inverse guard constant. Write $u$ for a
chart mean and $P$ for its symmetric factor. Matrix norms are operator norms
unless marked F. On pairs use the Euclidean and Frobenius product metric. Write
$\langle A,B\rangle=\tr (A^\top B)$ for matrices. Gaussian innovations are
independent standard normals unless sharing is specified.

There are $4\lambda$ doublings. At each doubling run one box solve. Divide
$[-\nu^{40},\nu^{40}]$ into bins of length $\nu^{-500}$ and try their upper
endpoints in parallel with $k_{\mathrm{rep}}$ parallel repetitions per guess. An
endpoint is correct if the box minimum belongs to its closed bin. Only the
analysis needs to know which endpoint is correct.

\begin{enumerate}
\item Each copy starts at $(0,I)$ in chart coordinates with no cuts, $\Lambda=I$
and $(\zeta,S)=(0,0)$. Initially and after a cut use one auxiliary batch for the
curvature and price inputs. Test the lower guard, settle completed intervals,
check variation and compute the price.
\item Predict by convex minimization, mix with the current iterate and use one
ordinary batch for a local minimization and comparison. A successful local test
updates only the current iterate and acceptance count. Reuse the prediction and
price until a cut. Finish at $N_{\mathrm{acc}}$ acceptances.
\item On rejection form a separating direction and solve the second prediction
problem. Update the cut data and obtain a column $v$. Check the covariance budget.
Draw a fresh private biased scalar \emph{after} all replies and decisions for this
iteration, and advance $(\zeta,S)$.
\item Cap each copy at $T$ iterations including acceptances. Settle any final
pending state. Copies use synchronized auxiliary and ordinary slots, with idle
slots allowed. A fresh comparison batch selects the lowest estimated objective
among feasible pairs across guesses and repetitions. Update the physical frame
once.
\end{enumerate}

If no candidate survives a solve, use $(0,I)$ in that chart. A failed physical
check terminates this continuous call with output zero. Otherwise return the final
recorded mean. All conditions for continuing or stopping are tests on recorded
data. To analyze success we fix the actual history at entry to each solve.

\subsection{The global objective and a change of temperature}\label{sec:A1.2}

Define
\[
 e(y)=2+p(y),\qquad \sigma=\mu=\nu^{-1},\qquad h(y)=\E e(y+\sigma Z)+\mu\|y\|^2/2 .
\]

The prefix construction gives $1\le e(y)\le2+\|y\|$ and Lipschitz constant at most
one. In the estimates below we allow the looser constant 5. Convexity and
Cauchy--Schwarz give
\[
 0\le\E e(y+\sigma Z)-e(y)\le5\sigma\sqrt d.
\]

All derivatives of Gaussian densities are polynomials times those densities.
Throughout the proof differentiation on a compact parameter neighborhood with
positive definite covariances is justified by an integrable polynomial times a
Gaussian tail. Gaussian differentiation gives $\|\nabla^2 h\|\le6\nu$, $\|\nabla^3
h\|\le10\nu^2$ on unit directions. Keep one bounded first directional difference
quotient of $e$ and move the other derivatives to the Gaussian. For unit
directions $v,w$ the scores are $v^\top Z/\sigma$ and $((v^\top Z)(w^\top
Z)-v^\top w)/\sigma^2$. The respective second moments are $\sigma^{-2}$ and
$(1+(v^\top w)^2)\sigma^{-4}$, by expanding $w$ along and perpendicular to $v$.
This gives the asserted bounds, including the quadratic.

For inverse temperature $A$ put
\[
 \Phi_A(x,R)=A\E h(x+RW)-\log|\det R|,\qquad
 g_A=\Phi_A-\min\Phi_A,
\]
with $R$ invertible. In the current frame $(x,R)$ let
\[
 \begin{aligned} F(y)&=Ah(x+Ry), &\mathcal J(u,P)&=\E F(u+PW),\\
 J(u,P)&=\mathcal J(u,P)-\log\det P, & P&=P^\top\succ0 .\end{aligned}
\]

These represent the law with frame $(x+Ru,RP)$. Every nonsingular Gaussian has
such a representation by taking the positive square root of its relative
covariance. Right orthogonal factors preserve the law. The objectives differ by a
frame constant. For a fixed chart, pointwise convexity gives joint convexity of
$\mathcal J$. The quadratic is strictly convex and coercive in the pair since $\E
\|x+R(u+PW)\|^2=\|x+Ru\|^2+\|RP\|_{\rm F}^2$. The barrier $-\log\det P$ has second
derivative $\tr (P^{-1}VP^{-1}V)\ge0$ along symmetric $V$ and diverges at a
singular limit with bounded norm. This proves existence and uniqueness of the
optimum law without requiring convexity on the set of all invertible factors.

Use coordinates at an unrestricted optimum. Stationarity gives the derivative of
$\mathcal J$ at $(0,I)$ as $(0,I)$. Its tangent implies
\[
 g_A\ge\Psi(P)=\tr P-d-\log\det P,\qquad
 \log\det P\le\sqrt{2dg_A}.
\]

The second bound sums the positive log eigenvalues using $e^t-1-t\ge t^2/2$ for
$t\ge0$. At the same law the gap after doubling is $2g_A+\log\det P$ minus the
minimum of this expression over all laws. The minimum is between $d(\log 2-1)$ and
0 by minimizing $2(p-1-\log p)+\log p$ and testing the old optimum. Also
$g_A+\log\det P\ge-d$. Hence
\begin{equation}\label{eq:A2}
 g_{2A}\le 2g_A+\sqrt{2dg_A}+d(1-\log 2),\qquad
 g_A\le g_{2A}+d.
\end{equation}

Start at $A=\nu^{-3}$ with $(x,R)=(0,\nu^2 I)$, optimal for the quadratic and
entropy alone. The other term costs at most $\nu^{-3}[2+5(\nu^2+\nu^{-1})\sqrt
d]<0.001d$. Double through $A=\nu$. At gap $\le2d$ the physical size obeys
$\|x\|+\|R\|_{\rm F}\le \nu^3$. Indeed comparison with $(0,I)$ costs at most
$\nu[2+5(1+\nu^{-1})\sqrt d+d/(2\nu)]<0.01\nu^2$, and $\log p\le A\mu
p^2/4+2\lambda$ by scalar maximization. Thus the square of the size is at most
$8\nu^4(0.01\nu^2+2d+2d\lambda)<\nu^6$.

\subsection{Which laws fit in a chart?}\label{sec:A1.3}

At the upper spectral constraint the factor gradient need not vanish. This creates
a possible loss of curvature in the next chart. We first control displacements in
these directions using the preceding chart. A continuous function of the recorded
factor will then compensate for the loss in the auxiliary measurements.

Write
\[
 c_0=1/16,\qquad C=1024d_0\sqrt\lambda,\qquad \delta_0=(16\sqrt\lambda)^{-1},
\]
and use the box
\[
 \mathcal D=\left\{(u,P):
 \begin{array}{l}
 \|u\|\le1280d\sqrt\lambda,\quad c_0 I\preceq P\preceq CI,\\
 P=P^\top,\quad \|P\|_{\rm F}^2\le80Cd
 \end{array}\right\}.
\]

The unscaled comparison point $(q,P_*)$ minimizes $J$ subject only to the spectral
interval. We will prove it lies in $\mathcal D$. Write $J_*=J(q,P_*)$. An accurate
solve returns $(\hat u,\hat P)\in\mathcal D$ with objective at most $\nu^{-100}$
above the box minimum. The next physical frame is $(x+R\hat u,R\hat P)$ using the
old $R$ twice.

At each entry let $\Pi$ be the projector onto eigenvalues $\ge C/2$ of the
preceding recorded factor, initially zero. Define $\Gamma$ by applying a scalar
function to that factor spectrally. The function is zero through $C/2$, linear up
to $3C/4$, then constant at one. Initially $\Gamma=0$. Put $g=\E \nabla F(W)$ and
$\overline H_0=\E \nabla^2 F(W)$.

\begin{aprop}[Induction over temperatures]\label{res:A1}
Assume that every earlier solve was accurate. At entry to the current solve, the
law has gap at most $d$, physical size at most $\nu^3$, $\|R^{-1}\|\le \nu^2$, and
\begin{equation}\label{eq:A3}
 \|g\|\le 10/\nu,\qquad \overline H_0+\Gamma\succeq (1-\nu^{-5})I,\qquad
 \tr \overline H_0\le2.2d.
\end{equation}

Every nonsingular Gaussian law of gap $g'$ at this temperature, in current
coordinates $(u,P)$, satisfies
\begin{equation}\label{eq:A4}
 W_*(u,P)=\tr P+\delta_0 \|u\|\le40(d+g').
\end{equation}

The spectral optimum lies in $\mathcal D$, and an accurate output has gap below
$0.08d$ from the unrestricted optimum.
\end{aprop}

\begin{proof}
At the first doubling \eqref{eq:A2} gives a gap below $d$. The starting factor
$\nu^2 I$ meets the inverse bound, and the size estimate above applies. The
quadratic has zero mean gradient and contributes $2I$ to $\overline H_0$. One
Gaussian integration by parts against the remaining gradient bounded by $10/\nu$
gives trace at most $10\sqrt d/\nu$ for that part. At any entry meeting the
physical bounds we have
\[
 \|\nabla^2 F\|_{\rm F}\le A\|R\|_{\rm F}^2\|\nabla^2 h\|\le6\nu^8,\qquad
 \|\nabla^3 F\|\le 10\nu^{12}\le \nu^{13}.
\]

The Hessian Frobenius norm remains below $\nu^9$ after adding a positive
semidefinite quadratic of operator norm at most one. The value and gradient have
bounds $\nu^8(1+\|y\|^2)$ and $\nu^8(1+\|y\|)$ from the global Lipschitz bound. On
$\mathcal D$ we may use $\nu^{30}$ for the absolute value, gradient norm and
Hessian norm of $J$ by the chain rule, $\E \|W\|^2=d$ and $P^{-1}\preceq16I$.

\topic{Bounding all laws}Assume \eqref{eq:A3} and the physical bounds at the
current entry. For a later entry we may use \eqref{eq:A4} only in the preceding
chart at this stage.

Consider $W_\Pi=\tr (\Pi P)+\delta_0 \|\Pi u\|$. It vanishes at the first entry.
Otherwise represent the same law by $(u',Q')$ in the preceding frame. Then $u=\hat
P^{-1}(u'-\hat u)$ and $P=\hat P^{-1}Q'O$ for an orthogonal $O$ by equality of
covariance products. We do not assume that the factors commute. In an eigenbasis
of $Q'$ each diagonal entry of $O\Pi\hat P^{-1}$ is bounded in absolute value by
$2/C$. By \eqref{eq:A4} in the preceding chart, the reverse inequality in
\eqref{eq:A2} and the preceding output gap $\le d$,
\begin{equation}\label{eq:A5}
 W_\Pi\le (2/C)[W_*(u',Q')+\delta_0 \|\hat u\|]\le (80/C)(g'+4d).
\end{equation}

Take a unit $v$ along $u$, arbitrary at zero. For $0\le t\le \delta_0$, let
$\overline H_t=\E \nabla^2F(W+tv)$. On $|v^\top W|\le10\sqrt\lambda$ the density
ratio $\exp(tv^\top W-t^2/2)$ is between $1/2$ and $2$. On the complement use $\nu^9$ times the two tail
probabilities, each $\le2\exp(-(10\sqrt\lambda-\delta_0)^2/2)$. The tail bound
follows by applying exponential Markov to both signs, using $\E
\exp(tW_1)=\exp(t^2/2)$ by completing the square. Thus
\[
 \overline H_0/2-\nu^{-20}I\preceq \overline H_t\preceq2\overline H_0+\nu^{-20}I,\qquad
 \tr \overline H_t\le5d.
\]

For the standard Gaussian density $\phi$, integration of $\partial_i(\phi b)$
gives $\E W_i b(W)=\E \partial_i b(W)$ for smooth functions and derivatives of
polynomial growth. Boundary terms vanish by Gaussian decay. Hence the derivative
of $\mathcal J$ at $(\delta_0 v,I)$ is $(g+\int_0^{\delta_0} \overline H_t
v\,dt,\overline H_{\delta_0})$. Its value there is at least $\mathcal
J(0,I)+\delta_0 g^\top v$. The tangent consequently gives
\[
\begin{aligned}
 \mathcal J(u,P)-\mathcal J(0,I)
 &\ge g^\top u+\int_0^{\delta_0}v^\top \overline H_t
              (u-\delta_0v)\,dt+\tr(\overline H_{\delta_0}(P-I)),\\
 v^\top \overline H_t u
 &\ge (1/2-\nu^{-5})\|u\|-\|\Pi u\|/2,\\
 \tr(\overline H_{\delta_0} P)
 &\ge (1/2-\nu^{-5})\tr P-\tr(\Pi P)/2 .
\end{aligned}
\]
For the last two inequalities use \eqref{eq:A3}, $\Gamma\preceq\Pi$ and
$\|\Pi u\|^2/\|u\|\le\|\Pi u\|$ when $u\ne0$. The base and shift
subtractions cost at most $5d+5d\delta_0^2$. After absorbing the gradient
error, both positive coefficients of $\delta_0\|u\|$ and $\tr P$ are at
least $0.49$. Using $\log p\le p/4+\log 4-1$ for each eigenvalue yields
\[
 g'\ge J(u,P)-J(0,I)\ge W_*(u,P)/5-W_\Pi/2-7d .
\]

Substituting \eqref{eq:A5} proves \eqref{eq:A4} since
$5g'+35d+(200/C)(g'+4d)\le40(d+g')$.

\topic{Gap contraction}The spectral optimum has gap $\le d$ by comparison with
$(0,I)$. Now \eqref{eq:A4} gives the mean radius and $\|P_*\|_{\rm F}^2\le C\tr
P_*\le80Cd$. Interpolate from $(0,I)$ toward the unrestricted optimum by fraction
$15/16$, then clip eigenvalues above $C$. The floor is respected. The trace before
clipping is $\le40d$ by \eqref{eq:A4}. Clipping reduces the covariance in positive
semidefinite order. Adding back an independent centered Gaussian with covariance
equal to the difference and applying conditional Jensen shows that the expectation
cannot increase. The entropy loss is at most $40d/C$ by $\log(p/C)\le p/C$. The
clipped competitor need only obey the spectral constraints since the spectral
optimum itself belongs to the box. Thus an accurate output has
\[
 g_{\mathrm{out}}\le d/16+40d/C+\nu^{-100}<0.08d .
\]

The next entry has gap $\le(0.16+0.4+1-\log 2)d<d$ by \eqref{eq:A2}.

\topic{Transfer of stationarity}It remains to prove the entry estimates at the
next doubling. Write $\sym (A)=(A+A^\top)/2$.

At the spectral optimum the mean derivative vanishes. Write $L_*=\E \nabla^2
F(q+P_*W)$. The symmetric factor gradient is $\sym (L_*P_*)-P_*^{-1}=Z_- - Z_+$,
where the positive semidefinite parts are supported on the floor and ceiling,
respectively. Indeed $P_*$ minimizes this linear functional on the interval. In an
eigenbasis of the functional every positive direction must attain the floor and
every negative direction the ceiling. A positive semidefinite constraint tight on
a unit vector annihilates it after shifting by the corresponding endpoint. In a
$P_*$ basis multiply entries by $2p_i p_j/(p_i+p_j)$ to get
\[
 \begin{gathered} P_*L_*P_*=I+E-D_+,\qquad E=c_0 Z_-,\qquad 0\preceq D_+=CZ_+\preceq\Pi_+,\\
 \quad 15\tr E+(1-1/C)\tr D_+\le d.\end{gathered}
\]

Here $\Pi_+$ projects onto the ideal ceiling. The last inequality is the tangent
of $J$ tested at $(0,I)$, and the upper bound on $D_+$ uses positivity. Thus
$P_*L_*P_*\succeq I-\Pi_+$. The physical Hessian multiplied by $A$ is bounded by
$6\nu^2I$. Apply these inequalities to $z=(RP_*)^{-1}y$ to get
$\|(I-\Pi_+)z\|\le\sqrt6\,\nu\|y\|$. The ceiling component is bounded by
$\|R^{-1}\|\|y\|/C$.

The strong convexity modulus in the product metric is at least
$A\mu/\|R^{-1}\|^2\ge \nu^{-8}$. Thus the recorded pair is within
$\delta=\nu^{-45}$ of the ideal pair and the inverse factor changes by
$\le256\delta$. In particular
\[
 \|(R\hat P)^{-1}\|\le\sqrt6\,\nu+\nu^2/C+256\delta \nu^2<\nu^2.
\]

On the spectral subspace of $\hat P$ below $3C/4$, the projection of any ideal
ceiling vector has norm at most $4\delta/C$ times its length, by applying $C
I-\hat P$ to that vector. If $P_{\rm high}$ denotes the recorded projection at or
above $3C/4$, then $\|\Pi_+y\|\le\|P_{\rm high} y\|+(4\delta/C)\|y\|$ by taking
adjoints. Squaring gives $I-D_++\Gamma_{\mathrm{new}}\succeq(1-10\delta/C)I$.

After doubling, the ideal gradient and matrix are $0$ and $2P_*L_*P_*$.
Transferring the arguments costs at most $\delta(1+\|W\|)$ in distance. The matrix
error is bounded by $2C^2 \nu^{13}\delta(1+\sqrt d)+4C\nu^9\delta$, and the
gradient error by $2C\nu^9\delta(1+\sqrt d)+2\delta \nu^8(1+\|q\|+\|P_*\|_{\rm
F})$. Both are below $\nu^{-10}$. Even after multiplying the operator error by $d$
the trace bound follows from $2(1+1/15)<2.2$ and the spectral lower bound follows
since $I-D_+\succeq0$. This proves \eqref{eq:A3} and completes the induction.
\end{proof}

For auxiliary measurements alone define
\[
 F^\sharp(y)=F(y)+y^\top\Gamma y/2,\qquad g_f=\nabla F^\sharp,\qquad
 H_f=\nabla^2 F^\sharp,\qquad H_0=\E H_f(W).
\]

\begin{acor}[Cost of the spectral correction]\label{res:A2}
On an accurate prefix we have
\begin{equation}\label{eq:A6}
 H_0\succeq I/2,\quad \tr H_0\le4d,\quad
 F^\sharp(q)-\E F^\sharp(W)\le(\log 80+6.25^2/2)d<24d .
\end{equation}
\end{acor}

\begin{proof}
Equations \eqref{eq:A3}--\eqref{eq:A5} give $\|\Pi q\|\le400d/(C\delta_0
)\le6.25\sqrt d$ and $\log\det P_*\le d\log 80$ by the arithmetic-geometric mean
inequality. Jensen and $J_*\le J(0,I)$ give the last inequality. The first two
follow from \eqref{eq:A3} and $0\preceq\Gamma\preceq I$.
\end{proof}

The target and ordinary minimizations always use the uncorrected objective.

\section{From failed local steps to a bound on cuts}\label{sec:A2}

\intro{Hypothesis for the success argument}
For Sections~\ref{sec:A2}--\ref{sec:A4} fix a solve entered after
\emph{every preceding solve has been accurate} in the sense of
Section~\ref{sec:A1.3}. This includes the first solve, with empty history.
Proposition~\ref{res:A1} and Corollary~\ref{res:A2} then apply to this
frame. The auxiliary states considered below belong to this one solve.
The sampling and work bounds in Section~\ref{sec:A5} will also cover
guarded requests on other histories.

The box now has two roles. It bounds the cost of a local search and contains the
same comparison point throughout the solve. We normalize the two coordinates
differently because a shift of the mean by order $\sqrt\lambda$ is affordable in a
local batch, whereas a change of the factor must have bounded Frobenius norm. The
prediction procedure will use cuts valid at the comparison point without knowing
its location.

\subsection{A local test and its separating direction}\label{sec:A2.1}

Let $\mathsf L(X,Y)=(H_xX,HY)$, $K_0=\mathsf L^{-1}\mathcal D$,
$z_*=(X_*,Y_*)=\mathsf L^{-1}(q,P_*)$. In particular
\[
 \|z_*\|\le \nu^3,\qquad \|Y_*\|_{\rm F}^2\le80Cd/H^2.
\]

In chart coordinates use the norm
$\|(u,P)\|_{\mathrm{loc}}^2=\|u\|^2/\lambda+\|P\|_{\rm F}^2$. Thus $\|\mathsf L
z\|_{\mathrm{loc}}=H\|z\|$. The box bound on $J$ ensures that the grid contains a
correct upper endpoint. Fix one with $J_*\le b\le J_*+\nu^{-500}$.

Write $z_c\in\mathcal D$ for the current unscaled pair. Given a price vector $c$
in the normalized mean space, compute a feasible prediction $\mathbf{m}\in K_0$ as in
Section~\ref{sec:A2.2}. Form
\[
 y=(1-\theta)z_c+\theta\mathsf L \mathbf{m} .
\]

Use a single ordinary batch with a pool centered at $y$ and a comparison pool at
$z_c$. Minimize $J$ on $\mathcal D\cap\{z:\|z-y\|_{\mathrm{loc}}\le r\}$ to
objective error $\nu^{-1200}$. Write $z$ for this feasible answer.
Section~\ref{sec:A5} gives value and gradient errors at most $\nu^{-2000}$
throughout the local region. Accept $z$ if
\[
 \widehat J(z)\le (1-\theta)\widehat J(z_c)+\theta b+\nu^{-400}.
\]

Before \emph{each} outer projected step and again before building a separating
halfspace, test the reported gradient $\hat g$. Abort this copy if $\|\hat
g\|>\nu^{40}$. In particular no step uses an unchecked gradient on a path with
inaccurate samples. On rejection keep $z_c$. With $\hat g=\widehat{\nabla J}(z)$,
define
\begin{equation}\label{eq:A7}
 \mathcal C=\{z_0\in K_0\mid
 \hat g^\top[(1-\theta)z_c+\theta\mathsf L z_0-z]\le-\nu^{-400}/3\}.
\end{equation}

Project $\mathbf{m}$ onto $\mathcal C$ to distance error $\nu^{-100}$, recording a feasible
$\hat p$. Abort the copy on failure or if $\|\hat p-\mathbf{m}\|<2.5$, \emph{before}
normalizing. Otherwise round $(\hat p-\mathbf{m})/\|\hat p-\mathbf{m}\|$ inward to obtain $e_j$ of
norm at most one. Use rounding error at most $\nu^{-90}$ and set
$s_j(z_0)=e_j^\top(z_0-\mathbf{m})$.

\begin{alemma}[Contraction or separation]\label{res:A3}
For a correct bin, accurate measurements and the stated optimization tolerances,
the gradient and distance checks pass. After $N_{\mathrm{acc}}$ acceptances the current
objective excess over $J_*$ is less than $\nu^{-350}$. Each rejection gives
$s_j(z_*)\ge2$.
\end{alemma}

\begin{proof}
The gradient bound follows from the $\nu^{30}$ bound on the box. For an
acceptance, subtract $J_*$ and use the bin width and the two value errors.
Iterating the resulting affine bound from an initial excess at most $d$ gives
\[
 d e^{-1024\lambda}+\nu^{-500}+
 (\nu^{-400}+2\nu^{-2000})/\theta<\nu^{-350},
\]
since $\theta>\nu^{-4}$.

Convexity and rejection put $z_*$ in this halfspace with slack at least
$\nu^{-400}/3$. Indeed the true first-order pairing toward the mixture with $z_*$
is at most the value difference, which is below $-\nu^{-400}+2\nu^{-2000}$. The
additional gradient error is at most $\nu^{4-2000}$. Every local feasible $z'$
satisfies $\hat g^\top(z'-z)\ge -\nu^{-500}$ by Taylor testing the segment at
fraction $\nu^{-600}$, using the $\nu^{30}$ Hessian bound and diameter below
$\nu^4$. In fact the local optimality error divided by the step is at most
$\nu^{-600}$ and the Taylor term is at most $\nu^{30+8-600}/2$. Any $z_0\in K_0$
with $\|z_0-\mathbf{m}\|\le3$ would put the mixture within $3\theta H=3r/4$ of $y$ in local
norm, contrary to \eqref{eq:A7} if $z_0\in\mathcal C$. Therefore the exact
projection of $\mathbf{m}$ on $\mathcal C$ is at distance $>3$. The unit vector toward it
pairs to at least 3 with every displacement to $\mathcal C$, by differentiating
the squared distance on feasible segments.

The distance guard therefore passes. Normalization changes the direction by at
most $2\nu^{-100}/3$ before rounding. The total direction error is below
$\nu^{-80}$, so the loss in the pairing is less than one on a set of diameter
below $\nu^4$.
\end{proof}

Append the constraint $s_j\ge1$ only to the prediction problem. Every such
constraint has slack at least 1 at the same point. The local solve itself always
uses the original box. Inconsistent guesses may abort on a failed feasibility or
arithmetic guard.

\subsection{The two prediction problems}\label{sec:A2.2}

Index rejections by $j$. The price $c_j$ is fixed before computing the prediction
$\mathbf{m}_j$. It stays fixed during any intervening acceptances. We first allow arbitrary
recorded prices with $\|c_j\|\le \nu^{1500}$. Only in Section~\ref{sec:A4} do we
specify them.

After learning a cut, we solve a second convex problem. The two solutions may be
far from the price on opposite sides. We need a bound on both distances in a
changing quadratic metric. This is the reason for the logarithm in the penalty
below.

Use normalized coordinates $z=(X,Y)$ in the prediction problems, store each $s_i$
with its original prediction $\mathbf{m}_i$, and initialize $\Lambda=I$ on the mean space,
$K=K_0$. Each old cut has a fixed $a_i\ge1$ and an accumulated $t_i\ge0$. For
outer products we identify the symmetric factor space with Euclidean space in an
orthonormal basis for the Frobenius inner product. Here $x_+=\max(x,0)$. Set
\[
 \phi_i(\varrho,t)=\frac{[(4a_i-\varrho)_+^2-t]_+}{16a_i^2},
\]
\[
 \mathcal P_j(z)=\frac{\beta}2\|Y\|_{\rm F}^2+\frac{\nu^{-10}}2\|X\|^2+
 \beta\sum_{i<j}v_i^\top(X-c_i)+\sum_{i<j}\phi_i(s_i(z),t_i).
\]

For $\omega=u^\top \Lambda^{-1}u$ and $b_u=\sqrt{1+\omega}$ define
\begin{equation}\label{eq:A8}
 h_\Lambda (u)=b_u-1-\log((1+b_u)/2),\qquad
 \nabla h_\Lambda (u)=\Lambda^{-1}u/(1+b_u).
\end{equation}

In whitened coordinates the tangential and radial Hessian eigenvalues are
$1/(1+b_u)$ and $1/[b_u(1+b_u)]$. Since $\Lambda \succeq I$, $h_\Lambda$ is
convex, with $\|\nabla h_\Lambda \|\le1$ and $1$-Lipschitz gradient.

Predict by minimizing $\mathcal P_j(z)+\beta h_\Lambda (X-c_j)$ over $K$. Given a
cut at its recorded approximate minimizer $\mathbf{m}=\mathbf{m}_j$, put $K'=K\cap\{s_j\ge1\}$.
Minimize the same objective on $K'$ with two changes.

\begin{itemize}
\item For each old cut put $r_i=4a_i-s_i(\mathbf{m})$ and $x_i=s_i(z)-s_i(\mathbf{m})$. Replace its
term by zero when $r_i\le0$. Otherwise put $\vartheta_i=(r_i^2-t_i)/(2r_i)$ and
use
\[
 \frac{[(r_i-x_i)_+^2-(r_i-\vartheta_i)^2]_+}{16a_i^2}.
\]
\item Add $-(3/8)\log s_j(z)$.
\end{itemize}

These are convex functions. One can check $2r_i x_i<r_i^2-t_i$ before evaluating
an active branch. Write $z'$ for the result, $p_j=z'-\mathbf{m}$, $u_0=\mathbf{m}_X-c_j$ and
$u=z'_X-c_j$. Set
\[
 v_j=\nabla h_\Lambda (u),\quad \Lambda_+=\Lambda +2u_0u_0^\top+2uu^\top,\quad
 a_j=s_j(z'),\quad t_j=0.
\]

Increase every old $t_i$ by $(e_i^\top p_j)^2$. Store $\Lambda_+$ and $K'$. The
displacement $p_j$ joins solutions at the same price. We use these same columns in
the forward and reverse determinant comparisons.

\begin{aprop}[Prediction bound for every prefix]\label{res:A4}
Assume $\|c_i\|\le\nu^{1500}$, the cut directions have norm at most one and
$s_i(z_*)\ge2$. Define each second problem at the recorded first answer. If both
feasible answers are within $\nu^{-10000}$ of their respective exact minimizers,
every prefix of $j\le T$ cuts satisfies
\begin{equation}\label{eq:A9}
 \sum_{i\le j}v_iv_i^\top\preceq I,\qquad
 \frac{j}{2}\le 1+\beta\left(\frac{\|Y_*\|_{\rm F}^2}{2}
 +\sum_{i\le j}v_i^\top(X_*-c_i)\right).
\end{equation}
\end{aprop}

The first inequality limits reuse of a direction. The signed sum in the second
will be bounded by the drift of a Gaussian average.

\begin{proof}
First use exact minimizers. For any fixed first answer $\mathbf{m}$, the exact second
minimizer minimizes the \emph{updated} $\mathcal P_{j+1}$ over $K'$. Indeed,
freeze the updated $t_i$ at this answer. At $x=x_i(z')$ the old frozen term is
active when $(r_i-x)_+^2>t_i+x^2$. For $r_i>0$ this is exactly $x<\vartheta_i$
since $\vartheta_i\le r_i/2$. Its slope with the new $t_i$ held fixed is
$-2(r_i-x)/(16a_i^2)$ there. At equality the subgradient interval from this slope
to zero also agrees with the replacement. Differentiating through the update of
$t_i$ would change the slope. When $r_i\le0$, $(r_i-x)_+^2\le x^2$, so the frozen
term admits slope zero, even if $r_i=t_i=0$ and $x<0$ give a tie with other
admissible slopes. The new slack term has slope $-3/(8a_j)$ and the smooth penalty
contributes $\beta v_j$. Thus every feasible directional derivative of the updated
objective is at least the corresponding derivative of the minimized second
objective. This proves the assertion, including ties.

\topic{Cost at the two endpoints}
For any slope $b$ in the subdifferential in $\varrho$,
\begin{equation}\label{eq:A10}
 \phi_i(\varrho+x,t+x^2)\ge\phi_i(\varrho,t)+bx .
\end{equation}

On the active quadratic branch expand until $x$ reaches $4a_i-\varrho$. Beyond this
point the right side is nonpositive. The zero branch and convex combinations prove
the rest. The new term contributes $9/16$. Use \eqref{eq:A10} in the direction
$p_j$ together with the first minimizer's nonnegative directional derivative,
keeping the factor quadratic remainder. Here $\min \mathcal P_j$ uses $K$ and
$\min \mathcal P_{j+1}$ uses $K'$. Since the minimum of $\mathcal P_j$ is at most
its value at $\mathbf{m}$, we get
\[
 \begin{aligned} \min \mathcal P_{j+1}-\min \mathcal P_j &\ge 9/16+\beta\|(p_j)_Y\|_{\rm F}^2/2\\
 &\quad+\beta[\nabla h_\Lambda (u)^\top u-\nabla h_\Lambda (u_0)^\top(u-u_0)].
 \end{aligned}
\]

Convexity bounds the bracket below by
\[
 h_\Lambda (u_0)+\nabla h_\Lambda (u)^\top u-h_\Lambda (u)
 =h_\Lambda (u_0)+\log((1+b_u)/2).
\]

For $b\ge1$, $b-1\ge2\log((1+b)/2)$, and the arithmetic-geometric mean gives
$\log((1+\sqrt{1+\omega})/2)\ge\frac14\log(1+\omega)\ge\frac18\log(1+2\omega)$.
Thus both the primal value at $u_0$ and the conjugate value at $\nabla h_\Lambda
(u)$ control a logarithm. For $\Lambda \succ0$ the ratio $\det(\Lambda
+zz^\top)/\det \Lambda$ is $1+z^\top \Lambda^{-1}z$, by whitening and
diagonalizing the rank-one term. Applying this twice and using inverse
monotonicity (diagonalize after whitening the smaller matrix) gives
\[
 \Delta\log\det \Lambda \le\log(1+2u_0^\top \Lambda^{-1}u_0)+\log(1+2\omega).
\]

Thus the bracket times $\beta$ pays at least $(\beta/8)\Delta\log\det \Lambda
=64\Delta\log\det \Lambda$. We keep $18\Delta\log\det \Lambda$. The unmodified
square-root penalty has conjugate gap $1-1/b_u$, which stays bounded at a large
second endpoint. This is the reason for \eqref{eq:A8}. The identity $(\Lambda
+uu^\top)^{-1}=\Lambda^{-1}-\Lambda^{-1}uu^\top \Lambda^{-1}/(1+\omega)$
follows by multiplication. It gives
\[
 v_jv_j^\top\preceq \Lambda^{-1}-(\Lambda +uu^\top)^{-1}\preceq \Lambda^{-1}-\Lambda_+^{-1}
\]
since $(1+b_u)^2\ge1+\omega$. Telescoping proves the covariance part of
\eqref{eq:A9}.

\topic{Counting in reverse order}
At a prefix end $t_i=\sum_{h>i}(e_i^\top p_h)^2$, $e_i^\top p_i=a_i$. On the
feasible set $\phi_i\le1$. If it is positive then $t_i<16a_i^2$. In reverse order,
Cauchy--Schwarz in the metric of the remaining columns gives
\[
 p_i^\top(I+\sum_{h>i}p_hp_h^\top)^{-1}p_i\ge a_i^2/(1+t_i)\ge1/17
\]
for each such term. Since $18\log(1+1/17)>1$, their sum is at most
$18\log\det(I+\sum p_ip_i^\top)$. The determinant of a positive definite block
matrix is at most the product of the diagonal block determinants. Indeed block
elimination leaves the second block reduced by a positive semidefinite matrix, and
whitening shows that determinant is monotone in this order. Hence the preceding
bound is at most
\[
 18\log\det \Lambda_{\mathrm{end}}+18\sum_i\|(p_i)_Y\|_{\rm F}^2 .
\]

Indeed $(p_i)_X=u-u_0$, so the mean block is bounded by $\Lambda_{\mathrm{end}}$,
and $\log(1+t)\le t$ pays the other block. Compare the lower bound summed from a
nonnegative initial minimum to the final objective at $z_*$. These determinant and
factor terms cancel in the required direction, and $\nu^{-10}\|X_*\|^2/2<1$.

\topic{Feasible approximate minimizers}
Take both answers feasible within $\delta=\nu^{-10000}$ of their own exact
minimizers. Objective error $\nu^{-21000}$ suffices by $\nu^{-10}$ strong
convexity. Define the second problem at the \emph{recorded} $\mathbf{m}$. Use exact
rational $\Lambda,a_i,t_i$ on recorded data and keep each $v_i$ defined by
\eqref{eq:A8} on these data, evaluating its square root as needed. All determinant
and inverse inequalities still hold for these columns.

All feasible points have norm below $\nu^4$, $a_i\in[1,4\nu^4]$, $t_i\le
\nu^{15}$, and the original slack penalties on the base are $\nu^{50}$-Lipschitz
in arguments and stored parameters on these ranges by their formulas. The
replacement slopes on the base are bounded by $\nu^{30}$ even at a very small
$r_i$, since only the active quadratic has nonzero slope. The active-branch test
$2r_i x_i<r_i^2-t_i$ avoids division by a small number when deciding which
derivative to use.

Moving the exact second minimizer by $\delta$ changes $v_j$ by at most $\delta$
and the updated objective uniformly by at most $\nu^{1600}\delta$ including the
price constant and all old terms. Its value at the recorded point therefore
exceeds the updated minimum by at most $3\nu^{1600}\delta$.

For the first optimality inequality let $\widetilde{\mathbf{m}}$ be the exact first
minimizer and apply \eqref{eq:A10} starting there with displacement to the
recorded $z'$. For each old cut the change in the increment of $t_i$ is bounded by
$(\|z'-\mathbf{m}\|+\|z'-\widetilde{\mathbf{m}}\|)\delta$ by the difference of squares. Hence using
the recorded increment in the updated objective costs at most $\nu^{80}\delta$ in
total. Replacing $\widetilde{\mathbf{m}}_X-c_j$ and the factor displacement in the lower
bound by their recorded counterparts costs at most another $\nu^{80}\delta$ by
\eqref{eq:A8}, since the two answers are in the base and $\|\nabla h_\Lambda
\|\le1$. Thus the contribution $9/16$ still leaves $1/2$ per cut. This proves
\eqref{eq:A9} without any continuity assumption on an active slope.
\end{proof}

\section{A curvature estimate along a biased Gaussian path}\label{sec:A3}

To turn the prefix bound into a bound on the number of cuts, we need an observable
quantity whose drift contains the unknown mean $X_*$. The tangent to the objective
provides the mean term. Its coefficient is a matrix $G$ that must be inverted. We
first protect the lower eigenvalues of $G$, then control changes of its inverse.
Both controls will have derivatives that enter the price.

The auxiliary state changes only on cuts. Write $\zeta$ for its displacement
vector and $S$ for the covariance removed from the identity. At the root $\zeta
=0,S=0$. For $0\le t\le1$ define
\[
 C_t=I-t^2 S,\quad
 \mathcal A_t \varpi=\E \varpi (t\zeta +C_t^{1/2}Z),\qquad
 \mathcal U_t \varpi (v)=\E \varpi (tv+\sqrt{1-t^2}\,Z).
\]

The invariant is $0\preceq S\preceq I/2$. In particular $C_1^{-1/2}$ is bounded. A
Gaussian sum gives $\mathcal A_1\mathcal U_t=\mathcal A_t$.

\subsection{Three weight systems on the same nodes}\label{sec:A3.1}

In the interpolation formulas, $i$ indexes nodes independently of the cuts. For
$i=1,\ldots,N$ put
\[
 \tau_i=\rho i^2/N^2,\qquad
 l_i=\prod_{j\ne i}\frac{j^2}{j^2-i^2}
 =(-1)^{i-1}\frac{2(N!)^2}{(N-i)!(N+i)!},
\]
and write $b_i=|l_i|$, $\gamma_i=b_i/(4i^2)$.

Factor $j^2-i^2$ to obtain the formula. Lagrange interpolation gives $\sum l_i
p(\tau_i)=p(0)$ for a polynomial $p$ of degree $<N$, by matching at $N$ distinct
nodes. Also $b_i\le2$, $\sum\gamma_i\le1$ by $\sum_{i\ge1}i^{-2}\le2$, and
$\gamma_i\tau_i=\eta b_i$.

The signs are essential to cancellation. The positive semidefinite matrix uses the
absolute coefficients without normalizing their sum. Define
\begin{equation}\label{eq:A11}
 \begin{aligned}G&=\sum_i b_i\mathcal A_{\tau_i}H_f, & \mathcal R(v)&=H_0-\sum_i l_i\mathcal U_{\tau_i}H_f(v),\\
 \psi(v)&=\|\mathcal R(v)\|_{\rm F}^2, &\mathcal E&=\mathcal A_1\psi .
 \end{aligned}
\end{equation}

\begin{alemma}[A scalar test for low curvature]\label{res:A5}
Fix a solve entered after all preceding solves were accurate, as in
Proposition~\ref{res:A1}. For every auxiliary state $(\zeta,S)$ of this solve
with $0\preceq S\preceq I/2$, $G$ is positive semidefinite and for every unit
vector $x$,
\begin{equation}\label{eq:A12}
 1/2\le x^\top H_0x\le x^\top Gx+\sqrt{\mathcal E}.
\end{equation}

In particular if an estimate of the smallest eigenvalue of $G$ with error
$\le1/32$ is below $1/4$, then $\mathcal E>1/32$. Otherwise $G\succeq \alpha_0 I$.

Uniformly in $v$, $\psi(v)\le \nu^{22}$. At the root
\begin{equation}\label{eq:A13}
 \mathcal E_{\mathrm{root}}\le (2N)^2\rho^{2N} \nu^{18}<\nu^{-1000}.
\end{equation}
\end{alemma}

\begin{proof}
Apply $\mathcal A_1$ to the residual in \eqref{eq:A11}. Since $\mathcal
A_1\mathcal U_t=\mathcal A_t$ and $H_f$ is positive semidefinite, the signed sum
in direction $x$ is at most $x^\top Gx$. Cauchy--Schwarz bounds the remaining
directional term by $\sqrt{\mathcal E}$. The first inequality uses \eqref{eq:A6}
at the entering frame. The bounds on physical size and inverse norm alone do not
imply it. If the test fails, the smallest eigenvalue is below $9/32$, so $\mathcal
E>(7/32)^2>1/32$. Otherwise it is at least $7/32>\alpha_0$. The uniform bound on
$\psi$ follows from $\|\mathcal R(v)\|_{\rm F}\le(1+2N)\nu^9$.

For the root estimate, use Gaussian orthogonality. The interpolation nodes are
small enough to suppress the high degrees, but low degrees need exact
cancellation. Expand $\exp(z^\top v-\|z\|^2/2)$ in monomials
$z^\alpha/\sqrt{\alpha!}$ for real $z$. Its coefficient functions are orthonormal
for standard Gaussian measure since the integral of the product of two generating
functions is $\exp(z^\top z')$. They span all polynomials by their leading terms.

A square-integrable function orthogonal to them has zero Gaussian-weighted
exponential transform by its power series, justified on complex compact sets by
Cauchy--Schwarz against Gaussian exponential moments. Evaluating on imaginary
arguments gives the zero Fourier transform of an integrable density. Convolution
with every centered Gaussian is then zero by the explicit Gaussian Fourier
integral and Fubini. For the integral, differentiating $\E e^{itW_1}$ and
integrating by parts gives $u^{\prime}(t)=-tu(t)$ with $u(0)=1$. Multiplication
over coordinates and rescaling give the Gaussian transform in every variance.
Testing against continuous compactly supported functions and taking the variance
to zero proves the density vanishes.

Averaging the generating function by $\mathcal U_t$ replaces $z$ by $tz$, so
degree $j$ receives multiplier $t^j$. The constant cancels in \eqref{eq:A11},
degrees 1 through $N-1$ vanish, and all remaining multipliers have magnitude at
most $2N\rho^N$. Sum squares over matrix entries and use $\|H_f\|_{\rm F}\le
\nu^9$ to get \eqref{eq:A13}. The algorithm never constructs this expansion.
\end{proof}

\intro{Why the entry condition matters}
Start at $(0,\nu^2 I)$ and use zero chart means and factors $I/16$ for
$\lambda$ doublings. These choices are in the boxes. The resulting
$R=\nu^{-2}I$ passes the inverse test at equality and the size test with
room to spare. At the next doubling $A=2\nu^{-2}$ and $\Gamma=0$, so
$H_f(y)\preceq 6\nu A\|R\|^2 I=12\nu^{-5}I$. This violates the first
inequality of \eqref{eq:A12}. The example uses feasible factors with no
guarantee of accuracy in the preceding solves.

\subsection{The derivative that contains the target}\label{sec:A3.2}

Write $d_f(y)=g_f(y)^\top y-F^\sharp(y)$. Define the tangent potential using the
unknown $q$ only for analysis.
\[
 \begin{aligned}\mathcal L&=\sum_i\gamma_i[F^\sharp(q)+\mathcal A_{\tau_i}(d_f-g_f^\top q)],\\
 b_0&=\sum_i\gamma_i\tau_i\,\mathcal A_{\tau_i}[H_f(y)y].\end{aligned}
\]

Each bracket is an average of the nonnegative tangent gap
$F^\sharp(q)-F^\sharp(y)-g_f(y)^\top(q-y)$. At the root, $\E d_f(W)=\tr H_0-\E
F^\sharp(W)$ by integration by parts. Equations \eqref{eq:A3}, \eqref{eq:A6} and
$\|q\|\le1280d\sqrt\lambda$ give $\mathcal
L_{\mathrm{root}}\le24d+4d+(10/\nu)\|q\|\le29d$. Differentiating at fixed $S$
gives
\begin{equation}\label{eq:A14}
 \nabla_{\zeta} \mathcal L=b_0-\eta Gq,\qquad
 b_E:=\nabla_{\zeta} \mathcal E=\E [C_1^{-1/2} Z\,\psi(\zeta +C_1^{1/2}Z)] .
\end{equation}

The first identity uses $\gamma_i\tau_i=\eta b_i$ and $\nabla d_f(y)=H_f(y)y$. The
second differentiates the outer Gaussian density. The algorithm estimates the
vectors $b_0,b_E$ and the arrays $G,\nabla_{\zeta} G$ in Section~\ref{sec:A5}.
Only the analysis forms $b_0-\eta Gq$. Neither $q$ nor $\nabla_{\zeta} \mathcal L$
is an input to the algorithm.

\subsection{A private scalar and its one-step drift}\label{sec:A3.3}

After choosing a direction $w$ with $S+ww^\top\preceq I/2$, update
\[
 \zeta'=\zeta +wz,\qquad S'=S+ww^\top .
\]

The continuous law for the scalar has standard normal density $\varphi(z)$
multiplied by $1+\operatorname{clip}_{[-1,1]}(z/L_0)$, a probability density by
oddness of the tilt. To analyze the drift, first consider the signed weight
$1+z/L_0$. For any fixed integrand of polynomial growth in use here, write
$\mathcal I=\mathcal A_t \varpi$ and $\mathcal I'$ at the new state.

\begin{alemma}[Restoring the covariance in one step]\label{res:A6}
For $0\le t\le1$ and a fixed integrand as above,
\begin{equation}\label{eq:A15}
 \int (\mathcal I'-\mathcal I)(1+z/L_0)\varphi(z)\,dz=L_0^{-1}w^\top\nabla_{\zeta} \mathcal I .
\end{equation}
\end{alemma}

\begin{proof}
Under the standard normal law the shift $twz$ restores the lost covariance
$t^2ww^\top$. For the linear part use $\int z\varphi(z)\mathcal
I'\,dz=\int\varphi(z)\partial_z \mathcal I'\,dz$ and differentiate the restored
integral in $\zeta$. All covariances here are uniformly positive. This proves
\eqref{eq:A15}, also for $t=1$ and the \emph{fixed} integrand $\psi$. Clipping and
finite sampling errors are bounded in Section~\ref{sec:A5}. Only the untilted
average is used to restore the covariance.
\end{proof}

\subsection{Controlling the inverse on aligned intervals}\label{sec:A3.4}

An individual inverse can be bounded whenever the lower test passes. This alone
does not control a sum of outer products with a different inverse on each column.
We monitor the squared changes on dyadic intervals. While an interval is open we
use an affine function of $G$, called its mark, so that the preceding drift
identity applies.

An endpoint is usable if it passes the lower test of Lemma~\ref{res:A5}. The
thresholds are applied to measurements, while the analysis keeps the exact values
at the visited states. Put $U=G^{-1}$ there. For accurate measurements $G\succeq
\alpha_0 I$. Time now counts cuts. For each length $1,2,4,\ldots,2^{\lceil\log_2 T\rceil}$
use consecutive aligned intervals starting at time 0. There are $J_{\rm
lev}\le5\lambda$ levels. For each completed interval $[\iota,t]$ with usable endpoints
write
\[
 Z_{\iota t}=\alpha_0 (U_t-U_\iota),\qquad X_{\iota t}=\tfrac12 Z_{\iota t}^2-Z_{\iota t}.
\]

Subscripts on $G,U$ in this subsection denote times. At level $h$ let
$P_e=\exp(\xi\sum X_{\iota t})$, $\xi=1/16$, using the intervals completed through the
start $\iota$ of the current interval. Start with $P_e=I$. During that interval define
\begin{equation}\label{eq:A16}
 Q_h=\xi \alpha_0 U_\iota P_e U_\iota,\qquad
 \mathcal M_h(j)=\tr P_e+\langle Q_h,G_j-G_\iota\rangle .
\end{equation}

This scalar is at least $(1-\xi)\tr P_e$ even at a bad endpoint since
$G_j\succeq0$ and $\alpha_0 U_\iota\preceq I$. At a usable end replace it by the trace
of the updated exponential. A lower-guard failure takes precedence and leaves all
marks \eqref{eq:A16} unsettled at that endpoint.

\begin{alemma}[Settlement at an interval endpoint]\label{res:A7}
Replacing the mark at a usable endpoint by the new trace cannot increase it. Thus
each level contributes at most $\langle Q_h,\Delta G\rangle$ to the change, with
$Q_h$ taken before the step.
\end{alemma}

\begin{proof}
Write $Z=Z_{\iota t}$. Since $0\preceq \alpha_0 U_\iota,\alpha_0 U_t\preceq I$,
$\|Z\|\le1$. Using $G_t\succeq \alpha_0 I$ and then multiplying out gives
\begin{equation}\label{eq:A17}
 Z^2\preceq \alpha_0 (U_t-U_\iota)G_t(U_t-U_\iota)=Z+\alpha_0 U_\iota(G_t-G_\iota)U_\iota .
\end{equation}

We use the following trace estimate. For symmetric $A,V$ with $\|V\|\le1/8$,
\[
 \tr e^{A+V}\le\tr e^A+
 \tr (e^A V)+\tr (e^A V^2).
\]

Indeed the derivative of the exponential at $B$ in direction $Y$ is $\int_0^1
e^{(1-r)B}Y e^{rB}\,dr$, by expanding the exponential and integrating powers.
Pairing this derivative with $X$ defines a positive symmetric bilinear form on
symmetric matrices. In an eigenbasis of $B$ the coefficient on entry $ij$ is
$\int_0^1 e^{(1-r)b_i+rb_j}dr\le(e^{b_i}+e^{b_j})/2$. Hence the quadratic form at
$X$ is bounded by $\tr (e^B X^2)$.

Along $B=A+tV$ let $g(t)=\tr (e^B V^2)$. By Cauchy--Schwarz for this form,
$|g'|\le\sqrt{g\tr (e^B V^4)}\le\|V\|g$. The second derivative of $\tr e^B$ is at
most $g(t)\le e^{1/8}g(0)$. Integrate twice and use $e^{1/8}/2<1$.

Apply this bound with $A=\xi\sum_{\mathrm{old}}X_{\iota t}$ and $V=\xi(Z^2/2-Z)$. Here
$\|V\|\le3/32$. Since $V^2\preceq (9/4)\xi^2 Z^2$, one has
$V+V^2\preceq\xi(Z^2-Z)$. Equation \eqref{eq:A17} proves the reset inequality.
Between successive cuts the increase is therefore at most $\langle Q_h,\Delta
G\rangle$ with the \emph{old} matrix. Within an interval this bound is equality
before settlement. No commutation between inverses, their differences and the
exponential is assumed.
\end{proof}

After settling a usable endpoint, stop if the measured norm of $\sum Z_{\iota t}^2$ at
any completed level reaches $10000\lambda$, with absolute measurement error at
most 1. The sum of linear $Z$ terms telescopes with norm at most 1 on each level.
At such a stop the updated trace is at least
\[
 \exp\big(\xi[(10000\lambda-1)/2-1]\big)>\nu^{300}.
\]

At any active interval start the norm of $P_e$ is at most
$\exp(\xi[(10000\lambda+1)/2+1])<\nu^{460}$. The level test precedes numerical
exponentiation. The proof uses exact state functions for the actual recorded
history and decisions.

\begin{alemma}[Covariance through the proposed update]\label{res:A8}
Within the solve of Lemma~\ref{res:A5}, suppose that all parent endpoints so far
were active and that the lower and variation tests met their error tolerances.
Under the hypotheses of Proposition~\ref{res:A4}, using the columns
$w_i=U_{i-1}v_i/B$ to norm error at most $\nu^{-3000}$ keeps the sum $S=\sum_i
w_iw_i^\top\preceq I/2$, including the step now proposed.
\end{alemma}

\begin{proof}
Before step $i$ decompose $[0,i-1]$ in binary aligned intervals with at most one
per level. Express $U_{i-1}$ as $U_0$ plus these differences. For fixed $x$ square
$v_i^\top U_{i-1}x$ by Cauchy--Schwarz with factor $J_{\rm lev}+1$. In detail, if
$\mathcal I_i$ is the binary decomposition, then
\[
 (v_i^\top U_{i-1}x)^2\le(J_{\rm lev}+1)
 \left((v_i^\top U_0x)^2+
 \alpha_0^{-2}\sum_{[\iota,t]\in\mathcal I_i}(v_i^\top Z_{\iota t}x)^2\right).
\]

For any fixed interval the contributing columns have $\sum v_i v_i^\top\preceq I$
by \eqref{eq:A9}. At a given level all distinct intervals used have already been
completed and their squared differences have total norm at most
$(10000\lambda+1)/\alpha_0^2$ for the unscaled inverse differences. Thus
\begin{equation}\label{eq:A18}
 \left\|\sum_i U_{i-1}v_i v_i^\top U_{i-1}\right\|
 \le (J_{\rm lev}+1)[1+J_{\rm lev}(10000\lambda+1)]/\alpha_0^2 < B^2/8 .
\end{equation}

This holds through the proposed column because its inverse is from an active
parent. The exact proposed directions have norms at most $8/B$, since
\eqref{eq:A9} gives $\|v_i\|\le1$. Summing the outer-product perturbations, each
at most $2(8/B)\nu^{-3000}+\nu^{-6000}$, over $T<\nu^4$ steps leaves $S\preceq
I/2$. Test the latter inequality explicitly before drawing the scalar. It cannot
be the first stop on an accurate path. The scale $B=O(\lambda^{3/2})$ suffices by
\eqref{eq:A18}.
\end{proof}

\section{Pricing a cut and amplifying success in parallel}\label{sec:A4}

We now specify the price used in Section~\ref{sec:A2}. The order matters. The
derivative is evaluated before predicting. The direction used in the drift
identity may depend on the entire ordinary batch. The scalar that realizes the
drift is still private at that point.

Put $Q=\sum_h Q_h$ for the current intervals. For a matrix function $G$,
$(\nabla_{\zeta} G)^*Q$ has entries $\langle\partial_{\zeta_k}G,Q\rangle$. Write
$\mathcal M_h$ for the current mark at level $h$. Define
\begin{equation}\label{eq:A19}
 \begin{aligned}\mathcal W&=\mathcal L+\nu^{30}\mathcal E+\nu^{-20}\sum_h \mathcal M_h,\\
 c^{\mathrm{ideal}}&=\frac{1}{\eta H_x}U[b_0+\nu^{30}b_E+\nu^{-20}(\nabla_{\zeta} G)^*Q].\end{aligned}
\end{equation}

Only $\mathcal W$ depends on $q$. The price can be estimated before choosing a
direction. Use a recorded price $c_j$ within $\nu^{-3000}$ of this expression, as
justified in Section~\ref{sec:A5.4}. Equations \eqref{eq:A6}, \eqref{eq:A13} and
the initial marks give $\mathcal W_0\le30d$.

\begin{alemma}[Price of a rejection]\label{res:A9}
At an active parent with accurate measurements use the tolerances of
Section~\ref{sec:A5}. Condition on the full history $\mathcal F$ through the
choice of the recorded direction, including every copy's replies. With the child's
marks still unsettled,
\begin{equation}\label{eq:A20}
 \begin{gathered}\E [\Delta\mathcal W\mid\mathcal F]
 \le -\kappa v_j^\top(X_*-c_j)+\nu^{-50},\\
 \kappa=\frac{\eta H_x}{B L_0}=2^{-45}H/\lambda^{7/2}.\end{gathered}
\end{equation}
\end{alemma}

\begin{proof}
By \eqref{eq:A14}--\eqref{eq:A16} the gradient being paired with $w/L_0$ is
$b_0+\nu^{30}b_E+\nu^{-20}(\nabla_{\zeta} G)^*Q-\eta Gq$. Indeed, for the ideal
direction $w=Uv_j/B$ the pairing is
\[
 \frac{v_j^\top U}{B L_0}
 \left(\eta H_x Gc^{\mathrm{ideal}}-\eta Gq\right)
 =-\frac{\eta H_x}{B L_0}v_j^\top(X_*-c^{\mathrm{ideal}}),
\]
since $q=H_xX_*$. This also explains why the price must include the derivatives of
the residual energy and of the matrix in the marks. Section~\ref{sec:A5} bounds
the scalar and numerical errors. Any subsequent settlements only decrease the
marks. Acceptance or holding the state changes no term.
\end{proof}

\subsection{A product bound without independent transcripts}\label{sec:A4.1}

\begin{aprop}[Simultaneous repetition]\label{res:A10}
Condition on the history of all preceding accurate solves, with incoming frame as
in Proposition~\ref{res:A1}, and fix one correct bin. The probability that all
$k_{\mathrm{rep}}$ copies fail and no required measurement misses its tolerance is
at most $\nu^{-100}$. This reasoning only requires fresh private draws at the
indicated times.
\end{aprop}

\begin{proof}
Analyze the $k_{\mathrm{rep}}$ copies together. In the proof only, freeze a copy
immediately before using data from the first batch whose error exceeds its
tolerance. If an auxiliary measurement fails after a scalar draw, keep the
unsettled marks of that child. All other stops also freeze. The measured guard
choices are used on accurate data. A freeze affects only the analysis. In
particular an inaccurate auxiliary batch cannot undo a draw already made.

Define a process for each copy using the analytical columns \eqref{eq:A8} on
recorded arguments.
\begin{equation}\label{eq:A21}
 Z^{\mathrm{pay}}=\mathcal W+
 \kappa\left(\frac1\beta+\frac{\|Y_*\|_{\rm F}^2}2+
 \sum_{\mathrm{cuts}} v_i^\top(X_*-c_i)\right)
 +(T-j)\nu^{-50},
\end{equation}
where $j$ counts the scalar draws of this copy. At both settled and unsettled
times it is at least $\mathcal W+\kappa j/(2\beta)$ by \eqref{eq:A9}. At the root
it is at most $32d$ since $\|Y_*\|_{\rm F}^2/2\le40Cd/H^2$ and \eqref{eq:A1}
holds. No target-dependent quantity in \eqref{eq:A21} is computed.

Between private scalar draws, data, coupled decisions, freezes and settlements
cannot increase any process. The new cut and its payment in \eqref{eq:A21} enter
together with the corresponding scalar draw. Condition on the full history just
before a synchronized set of draws. For each advancing copy the expected unsettled
value is at most its previous value by \eqref{eq:A20}.

The unsettled values depend on independent fresh scalars, one per advancing copy,
since the objective, directions, old marks and prices are fixed in this
conditioning. Inactive factors are constant. The conditional expected product is
therefore at most the old product by conditional independence and nonnegativity of
all factors. Afterward even a guard decision depending on a common public batch
can only reduce individual factors or leave them unchanged. This proves the
product bound by induction through the finite slots. In particular we never
condition on the event that all the measurements are accurate. Analytical freezes
can coexist with the actual, still running copies in the joint history.

In the absence of measurement misses, an unfinished copy either stops for low
curvature, stops for excessive variation, or runs out of iterations. The first two
have $\mathcal W>\nu^{28}$ by \eqref{eq:A12} or the trace bound. The last has
$j\ge T-N_{\mathrm{acc}}\ge T/2$ and hence
\[
 Z^{\mathrm{pay}}\ge \frac{\kappa T}{4\beta}=2^{14}d_0^2\ge 2^{14}d .
\]

The probability that all copies fail with no misses is at most
$(32/2^{14})^{16\lambda}=\nu^{-144}\le \nu^{-100}$ by Markov's inequality on the
product. All repetitions fit in the same slots.
\end{proof}

\intro{Origin of the logarithmic power}
Acceptances cost $O(\lambda H)$ per solve. The cut cost scale is $O(d B L_0/(\eta
H_x)+Cd/H^2)$ by \eqref{eq:A9} and \eqref{eq:A20}. The first term is
$O(d\lambda^{7/2}/H)$ and the second is smaller at \eqref{eq:A1}. Balancing gives
$H\asymp\sqrt d\,\lambda^{5/4}$. Only the doubling count adds another factor of
$\lambda$.

\section{Finite implementation and proof of the round bound}\label{sec:A5}

We give explicit polynomial budgets with considerable slack. Exact Gaussian
integrals, the best law, $q$, the true gap and all exact potentials are proof
objects. All sampled results are recorded at inverse-polynomial precision. The
continuous procedure needs only values of $e$, evaluated from subset batches. The
algorithm never constructs a net or requests a table for a future state. We use a
net only in the proof of uniform accuracy.

\intro{Entry checks}Before any solve, and on recording the new physical frame,
test
\[
 R^\top R\succeq \nu^{-4}I,\qquad \|x\|+\|R\|_{\rm F}\le \nu^3.
\]

Failure aborts all copies using this frame and returns zero. These are exact
rational tests on recorded data. For the second, put $p_x=\|x\|^2$,
$q_R=\|R\|_{\rm F}^2$, and check both $\nu^6-p_x-q_R\ge0$ and
$(\nu^6-p_x-q_R)^2\ge4p_x q_R$. For the first test use symmetric elimination as
described below. The bounds in Proposition~\ref{res:A1} ensure both tests pass on
an accurate prefix, including the final transfer of the inverse bound.

\subsection{Rational prefix queries and auxiliary measurements}\label{sec:A5.1}

A call for $e(y)$ at a rational argument uses the entire sorted chain in one
subset batch. For an ideal real point use a rational approximation constructed
from the sampled data, as specified below. Compute the value at this approximation
exactly before the final rounding. The Lipschitz bound controls the error even
across changes in the ordering. All simultaneous probes can choose their chains
independently of the returned values.

\begin{alemma}[Two observations at a shared outer point]\label{res:A11}
At fixed $(\zeta,S)$ with $0\preceq S\preceq I/2$, a single auxiliary batch with
ideal values of $e$ provides unbiased observations of $G,b_0,\nabla_{\zeta}
G,b_E$. The query points depend on the state and the fresh random draws alone,
with the physical frame, correction and temperature held fixed.
\end{alemma}

\begin{proof}
For a specified $y$ draw a smoothing innovation $Z'$ independent of the variables
determining $y$. Use the Hessian observation
\begin{equation}\label{eq:A22}
 \widehat H(y)=\frac{A}{\sigma^2}e(x+Ry+\sigma Z')\,
 R^\top(Z'Z'^\top-I)R+A\mu R^\top R+\Gamma .
\end{equation}

Its conditional expectation is $H_f(y)$ by differentiating the physical smoothing
density twice. The formula uses the independent physical noise even for a Hessian
evaluated inside another average. Conditional on $\zeta,S$ the auxiliary batch
needs these measurements.

\begin{itemize}
\item At each $\tau_i$, draw $Y=\tau_i \zeta +C_{\tau_i}^{1/2}Z$. Use $\widehat
H(Y)$, $\widehat H(Y)Y$ and the tensor with slices
$\tau_i(C_{\tau_i}^{-1/2}Z)_k\widehat H(Y)$. Weight these by
$b_i,\gamma_i\tau_i,b_i$, respectively. Their expectations summed over nodes are
$G,b_0,\nabla_{\zeta} G$. The last identity differentiates the density with
respect to its mean. Storing the tensor permits contraction with the subsequently
computed $Q$.
\item Draw a shared outer $V=\zeta +C_1^{1/2}Z$. Define $\tau_0=0$, $\pi_0=1$,
$\pi_i=-l_i$ for $1\le i\le N$. For each of two probes independently choose an
index $I_{\rm n}$ uniformly in $\{0,\ldots,N\}$ and draw fresh inner $Y'$ and
smoothing $Z'$. Form
\[
 W=(N+1)\pi_{I_{\rm n}}\,\widehat H(\tau_{I_{\rm n}} V+\sqrt{1-\tau_{I_{\rm n}}^2}\,Y').
\]

Compute the vector
\begin{equation}\label{eq:A23}
 (C_1^{-1/2}Z)\langle W_1,W_2\rangle .
\end{equation}
\end{itemize}

Conditionally on $V$, the two ideal observations are independent with mean
$\mathcal R(V)$ for the same fixed objective. Thus \eqref{eq:A23} has expectation
$b_E$ by \eqref{eq:A14}. All points are chosen before either reply. Squaring a
single noisy probe adds a variance term. Independent outer draws would remove the
conditional square. Sharing the inner noises would also break the factorization.
\end{proof}

The protection in \eqref{eq:A12} uses the exact nonnegative $\mathcal E$. No
sampled scalar is assumed nonnegative. The independence argument concerns the
ideal observations. Finite errors are controlled on the full batch below.

\textbf{Why share the outer point?} Consider the one-node interpolation rule with
$H_f(v)=1+\tfrac12\sin v$ in one dimension. This is a bounded positive Hessian.
Its residual is $\mathcal R(v)=-\tfrac12 e^{-(1-\rho^2)/2}\sin(\rho v)$. At $\zeta
=S=0$ the square of the outer average is zero and its mean derivative is zero.
After a step with $0<w^2<1/2$, the new outer average is a nonzero constant times
$\sin(\rho wz)$ as a function of the scalar $z$. Its square has strictly positive
expectation even under the untilted scalar. Thus \eqref{eq:A15} would already fail
at this first step for the square of the outer average. The conditional square
avoids this extra drift.

\subsection{One ordinary pool for the whole local search}\label{sec:A5.2}

At the proposal $(u_c,P_c)$ draw $W,Z'$ and get $e(x+R y+\sigma Z')$ at
$y=u_c+P_cW$. For $(u,P)$ in the local region define
\[
 V=P^{-1}(y-u),\quad
 Q_{\mathrm{loc}}=\frac{\det P_c}{\det P}\exp[(\|W\|^2-\|V\|^2)/2].
\]

Weight the value of $e$ by $A Q_{\mathrm{loc}}$ for the value and multiply further
by
\[
 \big(P^{-1}V,\ \sym (P^{-1}(VV^\top-I))\big)
\]
for the gradient. These are the likelihood ratio and derivatives of the candidate
log density at a fixed $y$. Indeed, at fixed $y$, $dV=-P^{-1}(du+dP\,V)$ and
$d\log\det P=\tr (P^{-1}dP)$. Add the known term $A\mu(\|x+Ru\|^2+\|RP\|_{\rm
F}^2)/2-\log\det P$ and its gradient $(A\mu R^\top(x+Ru),\,A\mu\sym (R^\top
RP)-P^{-1})$. The exact expectations give $J,\nabla J$. Use a separate pool for
the current point in the same round.

\begin{alemma}[Local reweighting]\label{res:A12}
For every feasible candidate in the local ball, $\E Q_{\mathrm{loc}}^4\le \nu$.
\end{alemma}

\begin{proof}
Put $\xi_{\rm loc}=P_c^{-1}(u-u_c)$, $\Sigma=P_c^{-1}P^2P_c^{-1}$. Then $\|\xi_{\rm loc}
\|\le16r\sqrt\lambda$ and $\|\Sigma-I\|_{\rm F}\le32r+256r^2<0.032$ by expanding
the two factors. In an eigenbasis with eigenvalues $\sigma_i$, the fourth moment
is a product of integrals with prefactor $\sigma_i^{-2}/\sqrt{2\pi}$ and exponent
$-2(t-(\xi_{\rm loc})_i)^2/\sigma_i+3t^2/2$. Completing each square gives
\[
 \log\E Q_{\mathrm{loc}}^4
 =\sum_i\left[-\frac32\log \sigma_i-\frac12\log(4-3\sigma_i)
 +\frac{6(\xi_{\rm loc})_i^2}{4-3\sigma_i}\right].
\]

The log terms together vanish to first order at 1 and are at most
$10(\sigma_i-1)^2$ since the second derivative is
$3/(2\sigma_i^2)+9/(2(4-3\sigma_i)^2)<8$ on this interval. Also
$6/(4-3\sigma_i)<7$. Hence the sum is at most $10(0.032)^2+7(16r)^2\lambda<\log
\nu$. This is where the extra $\sqrt\lambda$ allowed in the mean costs only a
fixed polynomial in the batch.
\end{proof}

\subsection{Finite sample sizes and accuracy}\label{sec:A5.3}

\begin{alemma}[Simultaneous measurement accuracy]\label{res:A13}
The total number of subset queries for one invocation of
Lemma~\ref{lem:continuous} over all temperatures is at most $\nu^{162000}$. With
probability at least $1-\nu^{-1000}$ the estimates of $G,b_0,b_E,\nabla_{\zeta} G$
and the ordinary values and gradients have joint error at most $\nu^{-11000}$ at
every guarded request, even if earlier solves were inaccurate. For a local pool
this includes every feasible point of its local region.
\end{alemma}

\begin{proof}
Use $N_{\rm row}=\nu^{160000}$ rows per pool or node, with independent ideal rows
conditional on the recorded past. Guard $\|\zeta \|\le \nu^6$ (automatic with
$T<\nu^4$, $\|w\|\le1$ and $|z|\le2L_0$), $0\preceq S\preceq I/2$, and the
physical and box bounds. The following estimates also apply at any guarded
proposal on a wrong guess. The word ``guarded'' refers to an actual request
satisfying the recorded bounds, including the spectral interval and the local
radius. The estimates compare with the true functions of that recorded state.

\topic{Moments}Every unweighted ordinary entry and every entire scalar entry of
\eqref{eq:A22}, its three uses above and \eqref{eq:A23} has $L^4$ norm below
$\nu^{200}$. For instance $\|Y\|$ and $\|V\|$ in the auxiliary experiment are
bounded by $\nu^6$ plus a sum of at most three Gaussian norms. The function $e$ is
bounded by three times one plus the norm of its argument. The score in
\eqref{eq:A22} costs at most $\nu^9(1+\|Z'\|^2)$ before multiplying by $e$. The
product in \eqref{eq:A23} costs two such scores, $(2N+2)^2$, a Frobenius pairing
and one additional normal factor. In the ordinary pool use $\|P^{-1}\|\le16$ and
the box radii $\le \nu^2$. These bounds give the stated margin, for example using
$\big\|\,\|Z\|\,\big\|_{L^p}\le\sqrt{pd}$ for even $2\le p\le64$ from the Gaussian
moment recursion and the triangle inequality in $L^{p/2}$. By Cauchy--Schwarz a
weighted ordinary entry has $L^2$ norm at most $\nu^{201}$.

\topic{Truncation and clipping}Zero out rows outside $[-\nu,\nu]$ (retaining the
fixed denominator $N_{\rm row}$). That is, set the whole summand to zero if any
sampled normal coordinate leaves this interval. On the other rows the analytic
estimate clips the ordinary log ratio to $[-48000\log \nu,48000\log \nu]$ before
exponentiating. The implemented endpoints are $\pm48000\lambda\,\widehat{\log 2}$,
where the rational $\widehat{\log 2}$ has absolute error at most $\nu^{-400000}$
by the series in Section~\ref{sec:A5.5}. Interval clipping changes by at most the
endpoint error $48000\lambda\nu^{-400000}$, which we charge below before
exponentiation. The window bias is below $\nu^{-30000}$ by Cauchy--Schwarz and the
Gaussian tail. Above the upper cutoff the bias is at most
$\nu^{201}(\nu/\nu^{192000})^{1/2}$ by the fourth moment and Markov. Raising the
tiny ratios to the lower cutoff costs $\le \nu^{200-48000}$. These bounds also
cover single-point comparison pools.

\topic{Sensitivity on the window}On this window all clipped scalar entries, and
their Lipschitz bounds in the local candidate and in the sampled coordinates
inside the window, are below $\nu^{48300}$. Indeed the normal norms are $\le
\nu^2$, the function $e$ is 5-Lipschitz, and derivatives of the ordinary log ratio
use $P^{-1}$ and at most quadratic polynomials in $V$. The exponential with the
exact cutoff is $\nu^{48000}$-Lipschitz, and $2\nu^{48000}$ suffices on the
enlarged interval containing both cutoffs. For the auxiliary coordinates require
\[
 \|\widehat\Gamma-\Gamma\|_{\rm F}\le \nu^{-300000},\qquad
 \|\widehat{C_t^{\pm1/2}}-C_t^{\pm1/2}\|_{\rm F}\le \nu^{-300000}.
\]

Use the ramp on $[0,C]$ and the two root functions on $[1/2,1]$, respectively, as
detailed in Section~\ref{sec:A5.5}. Matrix and vector sums here have fewer than
$\nu^{10}$ terms per row. The bound includes perturbations of a rounded value of
$e$ and of the known correction.

\topic{Uniform concentration}For a bounded variable in $[-K,K]$ the average of
$N_{\rm row}$ independent copies has deviation $t$ with probability at most
$2e^{-N_{\rm row}t^2/(2K^2)}$. Indeed the log moment generating function of the
centered variable has second derivative equal to a tilted variance, bounded by
$K^2$. Integrate twice, use independence and optimize exponential Markov in both
signs. Use $K=\nu^{48300}$ and $t=\nu^{-12000}$, giving exponent magnitude
$\nu^{39400}/2$. For the ordinary pool apply the bound on a proof-only mesh of
spacing $\nu^{-80000}$ of the feasible region. Its log size is $O(d^2\log \nu)$ by
subdividing a containing cube into cells of diameter at most this spacing and
taking one point per occupied cell. Interpolating the clipped expectations and the
sample means costs at most $2\nu^{48300-80000}$ per entry. This union bound covers
every adaptive local iterate. Auxiliary data require only a union over the
polynomial number of entries. No mesh is constructed.

\topic{Finite random bits}For finite coins use a grid of mesh
$\Delta=\nu^{-300000}$. On $[-\nu,\nu]$ put masses proportional to midpoint normal
densities. Round cumulative probabilities down to the dyadic mesh $\Delta^3$ and
use a fixed-length uniform bit string. The law of cells differs from the
continuous normal rounded to cells by $O(\Delta)$ in total variation, including
the tail, since the integral of the absolute density derivative is bounded. Use
the cell width times the midpoint density for each unnormalized mass, so their sum
stays bounded away from zero. One can compute unnormalized masses to absolute
error $\Delta^3$ before normalization and use nonnegative rounded masses. There
are $2\nu/\Delta$ cells. Midpoint integration costs at most
$\Delta\int|\varphi^{\prime}|$ in summed absolute error. Mass and cumulative
rounding cost $O(\nu\Delta^2)$ after normalization, and the Gaussian tail is
smaller than $\Delta$. The same discrete approximation works for the uniform index
in \eqref{eq:A23}. Matching the common mass of each cell couples each fresh draw
to the ideal cell, conditionally on the actual past. A union bound pays for any
mismatch. On matching cells, the Lipschitz estimates give negligible error.

Round the physical arguments and the exact prefix values to norm or absolute error
at most $\nu^{-300000}$. In a row use rational arithmetic on the rounded data,
computing each logarithm or exponential to error $\nu^{-400000}$. Including the
cutoff displacement, the clipped weight and both factors of \eqref{eq:A23}, the
deterministic error per entry is below $\nu^{-30000}$ on matched cells. In
particular, the factor $2\nu^{48000}$ multiplying the cutoff error fits this
allowance. Round each completed scalar row entry to the common dyadic mesh
$\nu^{-300000}$ \textbf{before summation}, including entries of vectors, matrices
and tensors. Sum those dyadics exactly, divide by $N_{\rm row}$ and round the
average. Since the denominator is fixed, the extra rounding error of the mean is
at most two mesh units. These error bounds hold for each realized pool.

\topic{Counting all requests}The number of bins is below $\nu^{541}$. Each bin
uses $16\lambda$ copies, each with at most $2T+2$ slots. Each slot needs at most
$N+3$ pools per copy, including node and comparison pools. Counting coordinates as
well, and summing over $4\lambda$ solves, there are fewer than $\nu^{600}$ pools
and fewer than $\nu^{161000}$ scalar random coordinates. The union bound for cell
mismatches is $O(\nu^{161000}\Delta)$, and the concentration exponent dominates
the logarithm of the number of tests, including mesh points. Conditional on any
past the fresh ideal pools obey the same bounds. Combining the preceding estimates
yields total failure probability below $\nu^{-1000}$ for the sampling tolerances.
Equivalently one can union bound first misses at guarded requests. We can
therefore use joint errors $\nu^{-11000}$ for $G,b_0,b_E,\nabla_{\zeta} G$ and
ordinary values and gradients, including summation and evaluation errors by using
guard digits. Each row of a pool at a given node uses at most two prefix chains,
each of length $d+1$. Counting all rounds together, $\nu^{162000}$ bounds the
number of subset queries per call of the lemma.

Only values on sampled chains are needed. In particular, the query count
does not include the dimension of the space of polynomials of degree $N$
used to prove \eqref{eq:A13}.
\end{proof}

\subsection{Guard order, prices and the scalar coin}\label{sec:A5.4}

Retain the measured symmetric $G$ at each visited state. Before inversion test the
least eigenvalue against $1/4$ to error $\le1/32$ including measurement. At active
endpoints the true inverse has norm $\le8$ and inverse errors are at most $128
\nu^{-11000}$ by the inverse difference identity, with negligible evaluation
error. Thus $\nu^4$ differences and squared sums permit variation-test error below
1. For spectral tests bisect a scalar shift between explicit Frobenius norm
bounds, using rational positive semidefiniteness tests. For example, an initial
interval with integer endpoints outside the sum of absolute entries suffices. Use
numerical error at most $1/64$ for the lower test and $1/2$ for variation. For
exact tests of positive semidefiniteness on rational data one can eliminate a positive diagonal pivot by
Schur complement, rejecting a negative diagonal or a nonzero entry in a zero
diagonal row. The elimination step follows by completing the square, and a zero
diagonal forces a zero row by the two-dimensional principal minors. On any branch
also require the recorded matrix to be at least $I/8$ before inverting it. The
test uses only rational arithmetic and passes whenever the preceding lower test
passes with the stated accuracy.

Only exponentiate at active interval starts, after testing variation. Use one
recorded inverse per endpoint in all differences, so the linear sum telescopes on
every branch. Along the segment joining the true and computed symmetric
exponential arguments the top eigenvalue is bounded by the larger endpoint bound.
The derivative formula in Section~\ref{sec:A3.4} bounds the error amplification in
Frobenius norm by the exponential of this bound. With the margin $\nu^{460}$, the
resulting joint error in $Q$ is below $\nu^{-10000}$ and $\|Q\|_{\rm F}\le
\nu^{470}$. In particular the active argument has norm $O(\lambda)$ by the
telescoping identity.

The analytic bounds on $H_f,\psi$ and Gaussian moments give
$\|b_0\|,\|b_E\|,\|\nabla_{\zeta} G\|_{\rm F}\le \nu^{100}$. The price
\eqref{eq:A19} has norm $<\nu^{1000}$ and can be recorded to norm error $\le
\nu^{-3000}$, since $\eta^{-1}<\nu$, $H_x\ge1$. The same tolerance suffices for
$w$. Record $w$ and scalar $z$ as dyadics and keep the exact sums $S=\sum
ww^\top$, $\zeta=\sum wz$. The analysis always uses these actual states. Abort a
copy if the recorded price exceeds $\nu^{1500}$ in norm, if $\|w\|>1$ or if
$S+ww^\top\not\preceq I/2$. Test each price before use and the latter two
conditions before drawing the scalar. Enforce the same bounds on incorrect
guesses.

For the biased scalar use the clipped density in Section~\ref{sec:A3.3} on
$[-2L_0,2L_0]$ with a dyadic grid of mesh at most $\nu^{-10000}$ within a factor
two. Normalize and round masses as for the ordinary normals. The tilted density
has bounded integrated absolute derivative. On the one-step line the entries of
$G$, $\mathcal E,\mathcal L$ and their first mean derivatives are bounded in joint
norm by $\nu^{200}(1+|z|^4)$ by \eqref{eq:A6}, \eqref{eq:A11}, \eqref{eq:A14}, the
growth bounds, $C_t\succeq I/2$ and Gaussian scores. Including all weights and old
$Q$ costs less than $\nu^{800}(1+|z|^4)$.

The error of replacing the signed tilt by the truncated clipped law is therefore
at most $\nu^{900}\exp(-L_0^2/4)$ by integrating the standard tail against the
polynomial. Discretizing the bounded interval adds at most $\nu^{900-10000}$ using
the derivative bounds. The directional and price errors cost at most
$\nu^{900-3000}$ in \eqref{eq:A20}. Their sum is below $\nu^{-50}$. The one-step
error does not require coupling a long trajectory to exact comparisons.

\subsection{Implementing the convex minimizations}\label{sec:A5.5}

\begin{aprop}[Work of the local computations]\label{res:A14}
All predictions, local minimizations and projections take polynomial bit time in
$\nu$ on the recorded data, with the integer interface charged as in
Section~\ref{sec:ring}. The work cap holds even if a guess is wrong or a
measurement fails. If every earlier solve was accurate, then for a correct bin
with accurate measurements these procedures produce feasible answers with the
required error whenever the corresponding step is reached. The cost bound requires
none of these success hypotheses.
\end{aprop}

\begin{proof}
The projected iterations below have fixed lengths determined by the desired
objective error. Their inner projections require only the recorded constraints.

\topic{Base projection}Both $\mathcal D$ and $K_0$ are products of a mean ball and
a spectral interval intersected with a Frobenius ball. Their diameters are below
$\nu^4$, and $(0,I)$ and $\mathsf L^{-1}(0,I)$ are centers of interior balls of
radii $1/4$ and $1/(4H)$, respectively. In particular the mean radius in the
normalized box is $1280d/H$, and $C$ is greater than one by a fixed margin.
Project the mean radially. For a symmetric input $Y$ the factor projection is
obtained by clipping the eigenvalues of $\alpha Y$ to the prescribed interval,
with $\alpha=1$ unless the Frobenius bound is violated. In the latter case
decrease $\alpha$ to achieve equality.

Indeed for a squared ball multiplier $t\ge0$ the penalized squared distance
reduces to projection of $Y/(1+t)$ on the interval. In a diagonalizing basis,
off-diagonal entries only increase the squared distance and diagonal entries must
lie in the interval. Complementary equality for the ball then proves optimality.
The clipped norm is continuous and nondecreasing in $\alpha\in[0,1]$ since the
floor is positive. The matrix is $\|Y\|_{\rm F}$-Lipschitz there.

Exact eigenvectors are unnecessary. On $[-K,K]$ a scalar Lipschitz function has a
degree-$j$ Bernstein approximant with uniform error $\le K\,\mathrm{Lip}/\sqrt j$.
After rescaling, the polynomial at $x\in[0,1]$ is the expectation of the function
at a binomial proportion of mean $x$ and variance $\le1/(4j)$. The spectral
theorem passes the bound to operator norm, with $\sqrt d$ loss in Frobenius norm.
Evaluate the polynomial by ordinary matrix arithmetic. This implements clipping
and the ramp, as well as square roots and inverse roots on intervals separated
from zero.

In particular for the three auxiliary matrix approximations of
Lemma~\ref{res:A13}, take $j$ large enough that the scalar approximation error is
at most $\nu^{-300000}/(4\sqrt d)$. Round the scalar coefficients to this same
absolute tolerance. At each eigenvalue the Bernstein basis is nonnegative and sums
to one, so coefficient errors pass through with factor one. This uses the spectral
theorem at a fixed input matrix. The remaining half of the Frobenius error budget
covers the final rounding.

Evaluate the matrix powers and sums exactly over the rationals on rounded rational
inputs. Individual binomial coefficients can approach $2^j$ up to polynomial
factors, so rounding each power separately at fixed precision can destroy the
accuracy. Matrix de Casteljau evaluation with exact rational operations provides
an explicit recurrence. With $X$ the rescaled matrix in $[0,I]$, start with the
coefficient multiples of $I$ and replace adjacent entries $U,V$ by $(I-X)U+XV$
until one remains. Diagonalization reduces this to the scalar Bernstein
recurrence. With a common denominator, its bit length grows at most linearly with
the degree times the input word length, up to polynomial factors in $d$.

Bisection in $\alpha$ with accurate norm tests suffices. At an ambiguous test the
computed radius is within a prescribed tolerance of the bound. If $P_1,P_2$ are
exact clipped factors at ordered parameters, their ordered nonnegative eigenvalues
give $\|P_1-P_2\|_{\rm F}^2\le|\|P_1\|_{\rm F}^2-\|P_2\|_{\rm F}^2|$. This
controls the distance even on flat intervals, including the test at $\alpha=1$.
Otherwise shrink the parameter interval using its Lipschitz bound.

To ensure feasibility, if the approximate point is within $e$ of a feasible point,
mix toward the fixed interior center of inradius $\varsigma$ by $2e/\varsigma$ for
$e<\varsigma /4$. The mixed point has room for another $e$ of rounding by
convexity. The displacement from the exact projection is at most $2e+(2e/\varsigma
)(D_b+e)$ for a base of diameter at most $D_b$. This gives arbitrarily accurate
feasible base projections with polynomial effort.

\topic{Projected steps}On a compact convex set of diameter $\le D_b$ for an
objective with reported gradient norms $\le L_b$, take $N_{\rm it}$ projected
steps of length $\alpha=D_b/(L_b\sqrt{N_{\rm it}})$ and average the pre-step
points. Use upper bounds at least one. If gradient errors are at most $e_g$,
subgradient inequalities have additional additive error $e_s$, and feasible
projections are within $e_p$ of exact, the gap is at most
\[
 D_b L_b/\sqrt{N_{\rm it}}+D_b e_g+e_s+(2D_b e_p+e_p^2)/(2\alpha).
\]

Indeed for an input $v$, its exact projection $p_v$ and any feasible $u$,
differentiation along the segment to $u$ gives $\langle v-p_v,u-p_v\rangle\le0$.
The squared distance to $u$ thus cannot increase under projection. Expanding the
squared distance after the gradient step, the inexact projection adds at most
$2D_b e_p+e_p^2$. Summing at a minimizer, dividing by $2N_{\rm it}\alpha$ and
using convexity gives the bound. To achieve gap $\delta$ take the next square
$N_{\rm it}\ge(10D_bL_b/\delta)^2$, and each remaining term $\le\delta/10$. In the
ordinary optimization apply this to the \emph{true} $J$ with the uniformly
accurate field. The clipped sample estimates need not themselves be gradients of a
convex function.

\topic{Further constraints}Suppose convex inequalities $h_i(z)\le0$ on the base
have a common point of slack $\varsigma >0$, which need not be known. For
$0<\delta\le1$ set $\upsilon=\min(\varsigma /4,\delta \varsigma /(20D_bL_b))$
using the unpenalized bound. Minimize on the base
\[
 F_b(z)+\frac{4(D_bL_b+1)}{\upsilon}\max(0,\max_i h_i(z)+2\upsilon)
\]
to gap $\delta/4$ with the enlarged subgradient bound. A comparator formed by
mixing the constrained optimum by $2\upsilon/\varsigma$ toward the slack point
incurs no penalty and increases the original objective by $\le\delta/10$. Since
the original objective range is $\le D_bL_b$, the positive tightened violation is
$\le\upsilon/4$. Thus every original constraint has slack at least $7\upsilon/4$
and the original objective gap is below $\delta$.

Extend the negative log of a new cut below 1 by its tangent at 1. All other
nonlinear terms have the bounds of Section~\ref{sec:A2}. On the base every
required bound is polynomial, including the coefficients of \eqref{eq:A7}. For
example, $\nu^{100}$ bounds the unpenalized subgradient norms of the prediction
problems by \eqref{eq:A8}, the cut slope bounds and $T<\nu^4$. The terms
containing old prices are constant in the optimization variables. A bound
$\nu^{50}$ suffices for ordinary true gradients, the gradients of squared
distances at the projection inputs and the coefficients of the additional
constraints. For an ordinary projected step the input is within the diameter of
the base from the last feasible point, since the step length times the gradient
bound is at most that diameter.

A near-maximizing constraint gives a subgradient with additive error its deficit.
For a norm within a tiny tolerance of zero one may use zero with additive error at
most that tolerance. Exact rational branch tests suffice for the slack quadratics.
Compute gradients from \eqref{eq:A8} to the necessary tolerance. After averaging,
any final dyadic rounding can be preceded by a sufficiently small mix toward the
interior base center, spending less than half of the remaining additional slack
and objective allowance. One can reduce the requested gap by a factor of two
first.

Use the last procedure for the prediction problems (common slack 1), and for the
squared-distance projection in \eqref{eq:A7} (slack $\nu^{-400}/3$). Squared
distance divided by two is 1-strongly convex, so objective error $e_p^2/2$ gives
distance $e_p$.

For ordinary optimization, \emph{project each step onto the base intersected with
the local ball} by using the penalty procedure only on the squared-distance
objective, with the additional constraint $\|z-y\|_{\mathrm{loc}}-r\le0$ and slack
$r$ at $y$. This inner computation uses known distances. Start the outer steps at
$y$. All empirical field calls are then within the proved region. The nesting has
depth one. The available $\nu^{-2000}$ ordinary errors suffice for gap
$\nu^{-1200}$ since $D_b<\nu^4$. Smaller tolerances required in the prediction
problems involve only stored data, with no further oracle sampling.

For example, the ordinary outer iteration can take $D_b=\nu^4$, $L_b=\nu^{50}$,
$N_{\rm it}=100\nu^{2508}$ and $e_p=\nu^{-2600}$. Then $\alpha=\nu^{-1300}/10$, so
the displayed projection error term is below $\nu^{-1200}/10$. Test $\|\hat g\|\le
\nu^{40}$ before multiplying by $\alpha$ and before constructing \eqref{eq:A7}.
The projection onto \eqref{eq:A7} uses a squared-distance objective even when the
halfspace may be infeasible. Check all its constraints and test $\|\hat p-\mathbf{m}\|\ge2.5$ before dividing. These checks ensure that the same arithmetic bounds
apply even to inaccurate data.

\topic{Arithmetic conventions and caps}Rationals may be retained for predictions,
constraints, prices and frame updates after the indicated rounding. The frame
products across $4\lambda$ updates have polynomial length with common dyadic
denominators. The sums defining $\Lambda,t_i$ use recorded endpoints, and the
formula for each $v_i$ can be stored with its rational input and one square root,
avoiding a growing nest of radicals. Inverses of guarded rational matrices can be
computed by elimination. Determinants and minors have polynomial bit lengths by
the product expansion after clearing denominators. The interpolation coefficients
can use the factorial formula or its ratio recursion.

For exponential evaluation on arguments of magnitude $K$ use Taylor truncation
with, for instance, $\lceil100(K+\log(1/e)+1)\rceil$ terms for error $e<1$, by the
factorial remainder. Indeed $j!\ge(j/e_{\rm nat})^j$ follows by integrating $\log
t$, where $e_{\rm nat}=\exp(1)$. After the indicated degree the absolute tail is
bounded by twice its first majorant term, since successive ratios are below $1/2$.
The same bound holds for symmetric matrices of norm $\le K$. Compute logarithms by
power-of-two scaling and the series $2\sum_{j\ge0}t^{2j+1}/(2j+1)$ with
$t=(x-1)/(x+1)$ on $1\le x\le2$. This series follows by integrating $2/(1-t^2)$,
and the tail after $j$ terms is at most $2|t|^{2j+1}/((2j+1)(1-t^2))$ since
$|t|\le1/3$. Allocate extra digits for the integer multiplying $\log 2$ after
scaling. No unbounded likelihood is exponentiated.

All the ranges and inverse error targets here are polynomial in $\nu$, or require
only polynomially many digits in $\nu$ for intermediate polynomial evaluations.
For example, rational powers in one Bernstein or Taylor evaluation have degree
polynomial in $\nu$, and can be formed exactly on rounded rational arguments
before final rounding. The entries of each sampled row are rounded to a fixed
common denominator before they are summed. Projection and optimization iterations
re-round with the indicated feasible error at each step. These rules use
polynomial sequential bit time, including the finite grids for scalar sampling.
Section~\ref{sec:ring} accounts separately for the exact integer oracle replies.
The per-chain cost includes their binary lengths.

Apply the same loop limits on every branch using the a priori bounds. Reject a
copy before inversion if a required test fails, before using an out-of-range
price, or on infeasible numerical outputs. Check feasibility of recorded
constraints on rational data. At an entry satisfying Proposition~\ref{res:A1},
correct guesses with accurate inputs satisfy the error margins proved above. On
other guesses the program need not determine whether a hidden feasible point
exists. It runs the bounded procedure, discards invalid outputs and never queries
outside the allowed domain. These checks also bound work on erroneous samples.

\subsection{Explicit bit schedule}\label{sec:A5.6}

Here is one choice of tolerances for the preceding procedures. They are
deliberately loose. All exponents refer to the same integer $\nu$, with
$\log_2\nu=\lambda$. A requested norm error $\nu^{-b}$ in at most $\nu^{10}$
entries can be met by rounding each to a dyadic mesh $\nu^{-b-10}$, copying
symmetric entries. Inequalities used for control flow compare the resulting
recorded rationals. An exact equality in such a comparison presents no numerical
termination question.

\intro{Constrained minimizations on stored data}Use the penalty construction with
$\delta=\nu^{-22000}$, $D_b=\nu^4$, original bound $L_b=\nu^{100}$ and $\varsigma$
equal to $1$, $\nu^{-400}/3$ or $r$, as applicable. This one accuracy suffices for
both predictions, the separating projection and each inner local projection.
Indeed the strong convexity lower bounds $\nu^{-10}$ for predictions and $1$ for
squared-distance objectives convert the gap to the required distances. The common
margin is only used in the proof, so the procedure does not have to find its
witness.

We have $\upsilon\ge\nu^{-22506}$. The multiplier is at most $\nu^{22611}$, and
$\nu^{22700}$ bounds the reported penalized subgradient norm including rounding.
Take $\nu^{90000}$ projected steps from the base center, with step length
$\nu^{-67696}$ and feasible base projection error $\nu^{-100000}$. In the
projected estimate the first term is $\nu^{-22296}$. Taking
$e_g,e_s\le\nu^{-30000}$ makes the second and third terms at most $\nu^{-29996}$
each. The projection term is at most $\nu^{-32299}$. Together these are less than
$\delta/4$.

For this schedule, linear inequalities and cut branch comparisons use exact
rationals. The norm constraint can only win the tightened maximum against zero at
a distance at least $r-2\upsilon$ from its center. Test this threshold by
squaring. Where active, its derivative divides by a norm bounded below by $r/2$.
Square roots in \eqref{eq:A8} have arguments at least one and all $\Lambda$ in
\eqref{eq:A8} satisfy $\Lambda \succeq I$. Compute the smooth parts and any active
norm derivative by rational bisection and ordinary rational arithmetic, to
absolute errors $\nu^{-100000}$ before multiplication by the penalty coefficient.
This leaves more than the required margin after summing fewer than $\nu^4$ cuts.
At exact ties take any of the active slopes. If an old replacement with tiny
positive $r_i$ is active, its derivative only uses $r_i-x_i$ and $a_i\ge1$. No
reciprocal of $r_i$ is needed for this gradient.

After averaging, mixing by $\nu^{-30000}$ toward the base center and rounding
within $\nu^{-40000}$ costs less than $\upsilon/2$ in any additional constraint
and less than $\delta/4$ in original objective. This follows from the diameter and
the bounds $\nu^{50}$ and $\nu^{100}$, respectively. The penalty comparison above
gives original excess at most $\delta/10+\delta/4$ before this rounding. The
center's inradius is at least $\nu^{-2}$. The rounded answer is feasible and
satisfies the original gap target. For the ordinary outer loop use the separate
step count in Section~\ref{sec:A5.5}. Its average has local radius slack at least
$r/N_{\rm it}>\nu^{-2510}$ because the first pre-step point is $y$. The same
mixing and rounding keep it in the local ball and use less than half the spare
objective tolerance. Thus each new stored iterate can have a fresh bounded
denominator.

\intro{Base projections and analytic functions}Base projection arguments have norm
below $\nu^{10}$, since the projected step moves at most the diameter bound from a
feasible point. Use a Bernstein degree $\nu^{610000}$ for clipping on this
interval and for the three auxiliary functions of Section~\ref{sec:A5.3} on their
indicated intervals, rounding coefficient values to error $\nu^{-310000}$. The
Lipschitz constants are at most two. Even with the loss $\sqrt d$, function error
before final rounding is less than $\nu^{-300001}$. For the Frobenius constraint
use a squared-radius tolerance $\nu^{-210000}$ and at most $110000\lambda$
bisections. Either ambiguity gives squared-distance error at most $2\nu^{-210000}$
by monotonicity, or the final interval gives distance error at most
$\nu^{10-110000}$. The radial projection of the mean is even simpler, with a
squared comparison first and division needed only outside a ball of
inverse-polynomial radius. These choices give base error below $e=\nu^{-100010}$
before mixing, leaving final feasible error below $\nu^{-100000}$ after the
inradius correction. Use the same inward convention for a unit direction,
shrinking an approximation by twice its norm-error bound before a final finer
rounding.

For likelihood clipping compute $\widehat{\log 2}$ with error $\nu^{-400000}$ by
the series at $t=1/3$ and compare the computed log ratio to the rational endpoints
$\pm48000\lambda\,\widehat{\log 2}$. On the normal grids one can omit the common
normalizing constant, use exactly $\Delta=\nu^{-300000}$ or $\nu^{-10000}$ and
compute each nonnegative unnormalized mass to error at most $\nu^{-910000}$ before
normalizing. Use exact rational cumulative sums of these dyadics, round cumulative
probabilities down to multiples of $\Delta^3$ and fix the last one at one.
Sampling now has a deterministic bit cap. The same cumulative rule on the rational
probabilities $1/(N+1)$ supplies the node index. For normal density exponents,
clipped log ratios and active matrix exponentials, the Taylor input magnitude is
bounded by a polynomial in $\nu$. A power-of-two upper bound on the magnitude and
an integer upper bound on $\log(1/e)$ suffice in the truncation rule, so no exact
transcendental comparison is needed.

\intro{Word lengths}A sum of $n_{+}$ integers of at most $b$ bits needs at most
$b+\lceil\log_2 n_{+}\rceil+1$ bits. In particular every computed row entry is
rounded to a multiple of $\nu^{-300000}$ before addition. Its absolute value is
below $2\nu^{48300}$. The exact sum of $\nu^{160000}$ rows has denominator
dividing $\nu^{300000}$ and a signed numerator of at most
$(300000+48300+160000)\lambda+3$ bits. Division by the row count still uses
$O(\lambda)$ bits. For a rational matrix with common denominator of $b$ bits and
numerators of at most $b$ bits, a degree-$j$ product uses at most $O(j(b+\log d))$
bits per numerator and denominator, by expanding an entry. Binomial coefficients
and common factorial denominators add at most $O(j\log(j+1))$ bits in a single
evaluation. For elimination, clearing denominators first makes every
Schur-complement entry a ratio of bordered minors, by the block determinant
identity. With row or symmetric pivoting and fractions reduced at every step these
minors have $O(d(b+\log d))$ bits for a $d$ by $d$ integer matrix. Euclidean
division gives polynomial bit cost. A common denominator for unrelated entries can
always be their product, of bit length at most the sum of the individual lengths.

All repeated nonlinear evaluations start from rounded data. The exact sums for
$\Lambda,t_i,\zeta,S$ use only products of recorded endpoints, directions and
prices, and each inverse or radical can be recomputed from them. In particular a
new $\Lambda$ is never formed by multiplying two previously unrounded inverses.
The physical products have only $4\lambda$ factors. This prevents recursive
doubling of word lengths over the much longer optimization loops. The original
integer replies enter only through the interface in Section~\ref{sec:ring}.
Nothing iterates up to the magnitude bound. On a failed branch use the same
arithmetic caps and discard any answer failing an explicit feasibility, size or
norm test. This gives a polynomial bound on sequential bit time, including all
inner iterations.
\end{proof}

\subsection{Selection, accuracy and worst-case cost}\label{sec:A5.7}

\begin{proof}[Proof of Lemma~\ref{lem:continuous}]
At the end of each solve compare \emph{all} feasible candidates by fresh ordinary
value pools centered at the candidates. This includes candidates from wrong
guesses. Suppose all preceding solves and the current measurements are
accurate. If one repetition in a correct bin has finished, the selected point
has gap below $\nu^{-350}+2\nu^{-2000}<\nu^{-100}$
from $J_*$. Thus the entry induction continues. If the entire frame has failed a
physical check, the continuous call has already stopped. By
Proposition~\ref{res:A10} and Lemma~\ref{res:A13}, a first failure across
$4\lambda$ solves has probability at most $4\lambda
\nu^{-100}+\nu^{-1000}<\nu^{-80}$. This uses the bound conditionally at every
entering frame, with no union over hypothetical histories.

An auxiliary batch and an ordinary batch together cost at most two rounds per
iteration across all bins and repetitions.
Allow two extra slots for terminal settlement and comparison. The cap is
\[
 4\lambda(2T+2)=O(\sqrt d\,\lambda^{13/4})=O(\sqrt d\, L^{13/4}).
\]

All polynomial degrees are fixed. On the accurate path at $A=\nu$ let
$g_{\mathrm{out}}=g_\nu(x,R)<0.08d$ by Proposition~\ref{res:A1}. Compare the
last law to the halfway interpolation between it and a point mass at a global
minimizing vertex $x_*$. The new factor is $R/2$ and the new mean is $(x+x_*)/2$.
Convexity and the entropy loss $d\log 2$ imply
\[
 \E h(x+RW)-h(x_*)\le 2(g_{\mathrm{out}}+d\log 2)/\nu .
\]

By Jensen, the smoothing bound and $\|x_*\|^2\le d$,
\[
 p(x)-\min p\le[2(0.08+\log 2)d+5\sqrt d+d/2]/\nu < (d+2)^{-10}.
\]

Thus no projection to a Euclidean unit ball is required. The outer algorithm clips
to the cube and evaluates prefixes. The failure probability is less than
$\nu^{-80}<(d+2)^{-12}$. This proves Lemma~\ref{lem:continuous} and completes the
proof of Theorem~\ref{thm:upper}.
\end{proof}

\clearpage

\paragraph*{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript preparation and editing.

\pdfbookmark[1]{References}{refs}


\begin{thebibliography}{99}
\setlength{\itemsep}{.45em}
\setlength{\parskip}{0pt}

\bibitem{AHS}
N.~Alon, H.~Huang and B.~Sudakov.
\href{https://doi.org/10.1016/j.jctb.2011.12.002}{Nonnegative $k$-sums, fractional covers, and probability of small deviations}.
\emph{Journal of Combinatorial Theory, Series B} 102(3), pp.~784--796, 2012.

\bibitem{BS20}
E.~Balkanski and Y.~Singer.
\href{https://doi.org/10.1145/3357713.3384287}{A lower bound for parallel submodular minimization}.
In \emph{STOC}, pp.~130--139, 2020.

\bibitem{CCK}
D.~Chakrabarty, Y.~Chen and S.~Khanna.
\href{https://doi.org/10.1137/22M147685X}{A polynomial lower bound on the number of rounds for parallel submodular function minimization and matroid intersection}.
\emph{SIAM Journal on Computing}, special section FOCS 2021,
pp.~FOCS21-1--FOCS21-29, 2023. \arx{2111.07474}.

\bibitem{CGJS22}
D.~Chakrabarty, A.~Graur, H.~Jiang and A.~Sidford.
\href{https://doi.org/10.1109/FOCS54457.2022.00030}{Improved lower bounds for submodular function minimization}.
In \emph{FOCS}, pp.~245--254, 2022. \arx{2207.04342}.

\bibitem{CGJS23}
D.~Chakrabarty, A.~Graur, H.~Jiang and A.~Sidford.
\href{https://proceedings.neurips.cc/paper_files/paper/2023/hash/d8a7f2f7e346410e8ac7b39d9ff28c4a-Abstract-Conference.html}{Parallel submodular function minimization}.
In \emph{Advances in Neural Information Processing Systems} (NeurIPS) 36,
pp.~68639--68654, 2023. \arx{2309.04643}.

\bibitem{DVZ}
D.~Dadush, L.~A.~V\'egh and G.~Zambelli.
\href{https://doi.org/10.1287/moor.2020.1064}{Geometric rescaling algorithms for submodular function minimization}.
\emph{Mathematics of Operations Research} 46(3), pp.~1081--1108, 2021.
\arx{1707.05065}.

\bibitem{EN}
A.~Ene and H.~L.~Nguyen.
\href{https://arxiv.org/abs/2610.25403}{A faster strongly polynomial time algorithm for submodular function minimization}.
Preprint, 2026. \arx{2610.25403}.

\bibitem{GJS}
A.~Graur, H.~Jiang and A.~Sidford.
\href{https://doi.org/10.1109/FOCS57990.2023.00126}{Sparse submodular function minimization}.
In \emph{FOCS}, pp.~2071--2080, 2023. \href{https://arxiv.org/pdf/2309.16632}{Full text, Definition~7.1}.

\bibitem{Jiang}
H.~Jiang.
\href{https://doi.org/10.1145/3566050}{Minimizing convex functions with rational minimizers}.
\emph{Journal of the ACM} 70(1), Article~5, pp.~1--27, 2023. \arx{2007.01445}.

\bibitem{JLSZ}
H.~Jiang, Y.~T.~Lee, Z.~Song and L.~Zhang.
\href{https://doi.org/10.1137/1.9781611977912.129}{Convex minimization with integer minima in $\OO(n^4)$ time}.
In \emph{SODA}, pp.~3659--3684, 2024. Revised full text, \arx{2304.03426}.

\bibitem{LSW}
Y.~T.~Lee, A.~Sidford and S.~C.-w.~Wong.
\href{https://doi.org/10.1109/FOCS.2015.68}{A faster cutting plane method and its implications for combinatorial and convex optimization}.
In \emph{FOCS}, pp.~1049--1065, 2015. \href{https://arxiv.org/pdf/1508.04874}{Full text, \S15.2.1}.

\bibitem{Lovasz}
L.~Lov\'asz.
\href{https://doi.org/10.1007/978-3-642-68874-4_10}{Submodular functions and convexity}.
In A.~Bachem, M.~Gr\"otschel and B.~Korte, editors,
\emph{Mathematical Programming: The State of the Art},
pp.~235--257. Springer, 1983.

\bibitem{PW}
Q.~Peng and P.~Wu.
Sublinear-round high-accuracy parallel convex optimization via shrinking
Gaussian frames. Zenodo preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25499982}{doi:10.5281/zenodo.25499982}.

\bibitem{Schrijver}
A.~Schrijver.
\href{https://doi.org/10.1006/jctb.2000.1989}{A combinatorial algorithm minimizing submodular functions in strongly polynomial time}.
\emph{Journal of Combinatorial Theory, Series B} 80(2), pp.~346--355, 2000.
\href{https://homepages.cwi.nl/~lex/files/minsubm6.pdf}{Full text}.

\bibitem{Topkis}
D.~M.~Topkis.
\href{https://doi.org/10.1287/opre.26.2.305}{Minimizing a submodular function on a lattice}.
\emph{Operations Research} 26(2), pp.~305--321, 1978.

\end{thebibliography}
\end{document}